\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{graphicx,booktabs,array,microtype,needspace}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=green!45!black]{hyperref}
\hypersetup{pdftitle={Exact optimality of pruning for merge trees: a proof of a conjecture of Pegoraro},pdfauthor={Santiago Pineda Montoya}}

\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt}
\setlist[itemize,1]{leftmargin=*,itemsep=2pt}

\newcommand{\R}{\mathbb{R}}
\newcommand{\bT}{\mathbf{T}}
\newcommand{\bG}{\mathbf{G}}

\newcommand{\bP}{\mathbf{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\LCA}{\operatorname{LCA}}
\newcommand{\fa}{\operatorname{fa}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\up}{{\uparrow}}
\newcommand{\dn}{{\downarrow}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\norm}[1]{\lVert #1\rVert_{\infty}}
\newcommand{\dI}{d_I}
\newcommand{\dIc}{d_I^{\,c}}
\newcommand{\dB}{d_B}
\newcommand{\eps}{\varepsilon}
\newcommand{\elder}{\prec}
\newcommand{\card}[1]{\##1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\begin{document}

\title[Exact optimality of pruning for merge trees]{Exact optimality of pruning for merge trees:\\ a proof of a conjecture of Pegoraro}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}


\begin{abstract}
Pruning a merge tree at a threshold $\eps$ removes, one at a time, the leaves whose terminal edge is shorter than $\eps$. Pegoraro proved that the coupling $C_\eps$ induced by the inclusion of the pruned tree has cost at most $\eps/2$, and conjectured that $C_\eps$ is a minimizing coupling. The conjecture is proved here in a sharper form. Pruning removes from the degree-zero barcode exactly the bars of length smaller than $\eps$, and the cost of $C_\eps$, the minimal cost of a coupling, the constrained interleaving distance, the interleaving distance and the bottleneck distance between a tree and its pruning are all equal to $r/2$, where $r<\eps$ is the largest removed bar length. The upper bound comes from an explicit interleaving that folds every removed branch onto the path of an older surviving leaf; the lower bound is a counting argument that applies verbatim to arbitrary couplings, interleavings and matchings of barcodes. Three consequences follow. Among the merge trees with at most $k$ leaves, the closest to a given tree in the interleaving distance is a pruning, at distance $\lambda_k/2$, where $\lambda_k$ is the $k$-th largest finite bar length. The least number of leaves of a tree within interleaving distance $\delta$ is one plus the number of bars longer than $2\delta$. The pruning bound of Pegoraro for two trees improves to $\dI(T,G)\le\max\{\dI(P_\eps(T),P_{\eps'}(G)),r/2,r'/2\}$, with independent thresholds. Heights are not assumed to be injective and all tie-breaking choices are covered; an example shows that vertices with exactly one child have to be excluded.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Merge trees record how the connected components of the sublevel sets of a function appear and merge, and the interleaving distance $\dI$ of Morozov, Beketayev and Weber~\cite{morozov2013} is the standard stable metric between them. Computing $\dI$ is hard: Agarwal, Fox, Nath, Sidiropoulos and Wang~\cite{agarwal2018} showed that it is NP-hard to approximate within a factor smaller than~$3$. One way to make computations feasible is to simplify the trees first, and the simplest device for this is \emph{pruning}: fix a threshold $\eps>0$ and remove, one at a time, a leaf whose terminal edge is shortest, as long as that edge is shorter than~$\eps$. The questions answered below are how far the pruned tree is from the original one, and whether pruning is the best way of reducing the number of leaves.

\subsection{Pruning and the conjecture of Pegoraro}
\label{subsec:intro-conjecture}

The combinatorial framework is the one of Pegoraro~\cite{pegoraro2025}. A \emph{coupling} between two merge trees $T$ and $G$ is a set $C$ of pairs of vertices subject to four axioms, and it has a cost $\norm{C}$ computed from the heights of the two trees; Theorems~1 and~2 of~\cite{pegoraro2025} show that, for trees with injective heights, two trees are $\delta$-interleaved exactly when some coupling has cost at most~$\delta$, so that $\dI(T,G)=\min_C\norm{C}$. The pruned tree $P_\eps(T)$ keeps a subset of the vertices of $T$, and the pairs $(v,v)$, for $v$ a vertex of $P_\eps(T)$, form the \emph{canonical coupling} $C_\eps$. Lemma~3 of~\cite{pegoraro2025} proves that $C_\eps$ is a coupling and that
\begin{equation}
\label{eq:intro-pegoraro-bound}
 \norm{C_\eps}\le\frac{\eps}{2},
\end{equation}
and Proposition~4 of~\cite{pegoraro2025} deduces that $\dI(T,G)\le\max\{\dI(P_\eps(T),P_\eps(G)),\eps/2\}$. Conjecture~2 of~\cite{pegoraro2025} (Claim~1 in the preprint version) then reads: ``The coupling $C_\eps$ is a minimizing coupling.'' The same article introduces \emph{constrained} couplings, borrowed from tree edit distances, and the constrained interleaving distance $\dIc\ge\dI$ obtained by minimizing the cost over them. The other conjecture of~\cite{pegoraro2025}, a minimax formula for $\dI$, is the subject of~\cite{pineda-minimax}.

\subsection{Main results}
\label{subsec:intro-results}

The statements use the following notation; the precise definitions are in Sections~\ref{sec:trees}--\ref{sec:pruning}. A \emph{finite merge tree} is a finite rooted tree with a height function that increases strictly towards the root and in which no vertex has exactly one child; heights are \emph{not} assumed to be injective. Its barcode $\cB(T)$ consists of one essential bar and a multiset $\cB_0(T)$ of finite bars $I=[b,d)$, one for each leaf other than an oldest one, of length $\ell(I)=d-b$. For $\eps>0$ and $\tau>0$ put
\begin{equation}
\label{eq:intro-r-N}
 r_\eps(T)=\max\bigl(\{\ell(I):I\in\cB_0(T),\ \ell(I)<\eps\}\cup\{0\}\bigr),
 \qquad
 n_\tau(T)=1+\card{\{I\in\cB_0(T):\ell(I)\ge\tau\}}.
\end{equation}
A \emph{run} of the pruning procedure at threshold $\eps$ makes an arbitrary choice whenever several leaves have a shortest terminal edge, and $P_\eps(T)$ denotes the outcome of any run. A coupling is \emph{admissible} when all the quantities entering its cost are defined; the only couplings that are not admissible consist of a single pair containing a root (Lemma~\ref{lem:admissible}).

\begin{introtheorem}[Exact cost and optimality of pruning]
\label{thm:A}
Let $T$ be a finite merge tree, let $\eps>0$, let $P=P_\eps(T)$ be the outcome of any run of the pruning procedure and let $r=r_\eps(T)$. Then $\cB_0(P)=\{I\in\cB_0(T):\ell(I)\ge\eps\}$ as multisets, the essential bars of $T$ and $P$ coincide, and
\begin{equation}
\label{eq:thmA}
 \norm{C_\eps}=\min_{C}\norm{C}=\dIc(T,P)=\dI(T,P)=\dB\bigl(\cB(T),\cB(P)\bigr)=\frac{r}{2},
\end{equation}
where the minimum is over all admissible couplings between $T$ and $P$, $\dIc$ is the minimum over the constrained ones, and $\dB$ is the bottleneck distance. In particular, $C_\eps$ is a minimizing coupling and it is constrained. Moreover $\dI(T,P)$ is attained by an explicit $r/2$-interleaving, and $P$ does not depend on the run when the heights of the leaves of $T$ are pairwise distinct.
\end{introtheorem}

The proof is in Section~\ref{subsec:proof-A}. For trees with injective heights, which is the setting of~\cite{pegoraro2025}, Theorem~\ref{thm:A} proves Conjecture~2 of~\cite{pegoraro2025}. It also replaces the bound~\eqref{eq:intro-pegoraro-bound} by the exact value $r_\eps(T)/2$, which is strictly smaller than $\eps/2$ and vanishes exactly when no leaf is removed. Optimality holds in three independent senses: no coupling, no interleaving and no matching of barcodes does better. The equality $\dI=\dB$ is special to the pair $(T,P_\eps(T))$: in general only $\dB\le\dI$ holds~\cite{morozov2013}, and the inequality can be strict, see Beers and Grindstaff~\cite{beers2025}. Likewise, the equality $\dIc=\dI$ is established for these pairs only, and nothing is claimed about the conjecture of~\cite{pegoraro2025} that $\dIc$ is a metric.

The lower bounds in Theorem~\ref{thm:A} are instances of a general obstruction: a tree that is close to $T$ must have many leaves.

\begin{introtheorem}[Capacity and optimal simplification]
\label{thm:B}
Let $T$ be a finite merge tree with $n\ge2$ leaves and let $\lambda_1\ge\lambda_2\ge\dots\ge\lambda_{n-1}>0$ be the lengths of its finite bars, with multiplicity. Let $G$ be a finite merge tree.
\begin{enumerate}
\item\label{thmB:capacity} If $\tau>0$ and $\dI(T,G)<\tau/2$, or $\dB(\cB(T),\cB(G))<\tau/2$, or some admissible coupling between $T$ and $G$ has cost smaller than $\tau/2$, then $G$ has at least $n_\tau(T)$ leaves.
\item\label{thmB:budget} For $1\le k<n$,
\[
 \min\bigl\{\dI(T,G): G\text{ has at most }k\text{ leaves}\bigr\}=\frac{\lambda_k}{2},
\]
and the minimum is attained by a pruning $P_\eps(T)$. The same holds with $\dI$ replaced by $\dIc$ or by the minimal cost of an admissible coupling.
\item\label{thmB:tolerance} For every $\delta\ge0$,
\[
 \min\bigl\{\card{L(G)}:\dI(T,G)\le\delta\bigr\}=1+\card{\{i:\lambda_i>2\delta\}},
\]
where $L(G)$ is the set of leaves of $G$, and the minimum is attained by $T$ itself or by a pruning of $T$.
\end{enumerate}
\end{introtheorem}

The proof is in Section~\ref{subsec:proof-B}. Simplification guided by persistence goes back to Edelsbrunner, Letscher and Zomorodian~\cite{elz2002}. For discrete functions on surfaces, Bauer, Lange and Wardetzky~\cite{blw2012} minimized the number of critical points among the functions within supremum distance $\delta$ of a given one: the optimum removes the homological noise of persistence less than $2\delta$ and meets the lower bound given by the stability theorem of persistent homology. Theorem~\ref{thm:B} is the corresponding statement for merge trees and the interleaving distance, with the same threshold $2\delta$: here the competitor is an arbitrary tree, not a function on a fixed domain, and the lower bound~\ref{thmB:capacity} is obtained by counting leaves rather than from a stability theorem. With respect to~\cite{pegoraro2025}, where pruning is a device for reducing the size of the trees, parts~\ref{thmB:budget} and~\ref{thmB:tolerance} show that no other reduction to the same number of leaves is closer to $T$.

The fold that produces the interleaving of Theorem~\ref{thm:A} also compares two different trees with their prunings.

\begin{introtheorem}[Stability under pruning]
\label{thm:C}
Let $T$ and $G$ be finite merge trees and let $\eps,\eps'>0$. For any outcomes $P_\eps(T)$ and $P_{\eps'}(G)$ of the pruning procedure,
\begin{equation}
\label{eq:thmC}
 \dI(T,G)\le\max\Bigl\{\dI\bigl(P_\eps(T),P_{\eps'}(G)\bigr),\ \frac{r_\eps(T)}{2},\ \frac{r_{\eps'}(G)}{2}\Bigr\}
\end{equation}
and
\begin{equation}
\label{eq:thmC-two-sided}
 \bigl|\dI(T,G)-\dI\bigl(P_\eps(T),P_{\eps'}(G)\bigr)\bigr|\le\frac{r_\eps(T)+r_{\eps'}(G)}{2}.
\end{equation}
Inequality~\eqref{eq:thmC} is an equality for $G=P_\eps(T)$ and $\eps'\le\eps$.
\end{introtheorem}

The proof is in Section~\ref{subsec:proof-C}. Proposition~4 of~\cite{pegoraro2025} is the case $\eps=\eps'$ of~\eqref{eq:thmC} with the two radii replaced by the common upper bound $\eps/2$. In~\eqref{eq:thmC} the two thresholds are independent and each tree contributes only the length of its largest removed bar, so the error term vanishes for a tree that pruning leaves untouched. The triangle inequality alone gives the sum $\dI(P_\eps(T),P_{\eps'}(G))+(r_\eps(T)+r_{\eps'}(G))/2$ on the right of~\eqref{eq:thmC}; the maximum is what the fold adds.

The last statement describes the family of all prunings of one tree.

\begin{introcorollary}[Nested prunings]
\label{cor:D}
Let $T$ be a finite merge tree and $0<a\le b$. Every outcome of pruning $P_a(T)$ at threshold $b$ is an outcome of pruning $T$ at threshold $b$, and
\begin{equation}
\label{eq:corD}
 \dI\bigl(P_a(T),P_b(P_a(T))\bigr)=\frac12\max\bigl(\{\ell(I):I\in\cB_0(T),\ a\le\ell(I)<b\}\cup\{0\}\bigr).
\end{equation}
Consequently, if $0<a\le b\le c$, $T_a=P_a(T)$, $T_b=P_b(T_a)$ and $T_c=P_c(T_b)$, then
\[
 \dI(T_a,T_c)=\max\{\dI(T_a,T_b),\dI(T_b,T_c)\}.
\]
\end{introcorollary}

The proof is in Section~\ref{subsec:proof-D}. The identity is an ultrametric relation along the nested family of prunings of a fixed tree; it says nothing about the interleaving distance between unrelated trees.

\subsection{Method and organization}
\label{subsec:intro-method}

Three ideas carry the proofs, and Figure~\ref{fig:dependencies} shows how they combine.

The first is the identification of pruning with a truncation of the barcode. An \emph{elder order} is a total order of the leaves that refines their heights; it assigns to each leaf a bar by the elder rule. A leaf with a shortest terminal edge is never the eldest leaf below its father, so removing it deletes exactly its own bar and changes no other (Lemma~\ref{lem:one-step}). Iterating, pruning at threshold $\eps$ keeps exactly the leaves whose bars have length at least~$\eps$ (Theorem~\ref{thm:truncation}). When several leaves have the same height the elder order has to be chosen according to the run, and Lemma~\ref{lem:adapted} shows that this is always possible.

The second idea is the \emph{elder fold} (Proposition~\ref{prop:fold}): every removed branch hangs from a vertex of the pruned tree, and it is folded, at constant height, onto the path that joins that vertex to the eldest leaf below it, which survives. The fold is a height-preserving $1$-Lipschitz retraction onto the pruned tree, and it differs from the identity only below height differences smaller than $r_\eps(T)$. Composing it with shifts gives the interleaving of Theorem~\ref{thm:A} and the maps of Theorem~\ref{thm:C}.

The third idea is a \emph{capacity} count (Section~\ref{sec:capacity}). Two leaves whose bars have length at least $\tau$ only meet at a height exceeding both of them by at least $\tau$. A coupling of cost smaller than $\tau/2$, an interleaving with parameter smaller than $\tau/2$ or a matching of barcodes of cost smaller than $\tau/2$ must therefore keep these leaves apart, and this requires as many leaves in the other tree. The argument uses no stability theorem, and for couplings it uses only the deletion cost of the leaves, so it covers couplings whose minimal elements are internal vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,node distance=7mm and 9mm,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=4pt,text width=31mm},
  main/.style={box,very thick}]
\node[box] (elder) {Elder orders and bars\\ Section~\ref{sec:elder}};
\node[box,right=of elder] (trunc) {Pruning is truncation\\ Theorem~\ref{thm:truncation}};
\node[box,right=of trunc] (fold) {Elder fold\\ Proposition~\ref{prop:fold}};
\node[box,below=of elder] (cap) {Capacity\\ Propositions~\ref{prop:capacity-couplings}--\ref{prop:capacity-barcodes}};
\node[box,below=of trunc] (canon) {Canonical coupling\\ Proposition~\ref{prop:canonical}};
\node[box,below=of fold] (inter) {Explicit interleaving\\ Proposition~\ref{prop:fold-interleaving}};
\node[main,below=of cap] (B) {Theorem~\ref{thm:B}};
\node[main,below=of canon] (A) {Theorem~\ref{thm:A}};
\node[main,below=of inter] (C) {Theorem~\ref{thm:C}};
\node[main,below=of A] (D) {Corollary~\ref{cor:D}};
\draw[->] (elder) -- (trunc);
\draw[->] (trunc) -- (fold);
\draw[->] (elder) -- (cap);
\draw[->] (trunc) -- (canon);
\draw[->] (fold) -- (inter);
\draw[->] (fold.south west) -- (canon.north east);
\draw[->] (cap) -- (B);
\draw[->] (cap.south east) -- (A.north west);
\draw[->] (canon) -- (A);
\draw[->] (inter.south west) -- (A.north east);
\draw[->] (fold.east) -- ++(5mm,0) |- (C.east);
\draw[->] (A) -- (B);
\draw[->] (A) -- (C);
\draw[->] (A) -- (D);
\end{tikzpicture}
\caption{Logical dependencies between the main steps.}
\label{fig:dependencies}
\end{figure}

Section~\ref{sec:trees} fixes the model of merge trees, their realizations, shifts and interleavings, and proves that continuous maps which raise heights by a constant commute with shifts. Section~\ref{sec:elder} treats elder orders, bars and the bottleneck distance. Section~\ref{sec:couplings} recalls couplings, their costs and constrained couplings from~\cite{pegoraro2025}, and determines which couplings have a defined cost. Section~\ref{sec:pruning} proves that pruning is truncation. Section~\ref{sec:fold} constructs the fold, the interleaving and the cost of the canonical coupling. Section~\ref{sec:capacity} contains the capacity bounds, and Section~\ref{sec:proofs} assembles the proofs of Theorems~\ref{thm:A}--\ref{thm:C} and Corollary~\ref{cor:D}. Section~\ref{sec:scope} discusses the hypotheses: an example shows that vertices with one child must be excluded, and the remaining conventions are shown to be harmless. Section~\ref{sec:checks} reports exact finite checks, and Section~\ref{sec:conclusions} states what the results settle and what they leave open.

\subsection{An example}
\label{subsec:intro-example}

The smallest example in which pruning removes two leaves already shows all the quantities of Theorem~\ref{thm:A}. Let $T$ be the tree with a root of height $10$ and four leaves of heights $0$, $2$, $7$ and $9$, drawn in Figure~\ref{fig:example}. The eldest leaf is the one of height $0$; the other three die at the root, so $\cB(T)$ consists of the essential bar $[0,\infty)$ and the finite bars $[2,10)$, $[7,10)$, $[9,10)$ of lengths $8$, $3$, $1$. At threshold $\eps=4$ the procedure removes the leaf of height $9$ (terminal edge $1$), then the leaf of height $7$ (terminal edge $3$), and stops because the remaining terminal edges have lengths $10$ and $8$. Thus $r_4(T)=3$, $P_4(T)$ has the leaves of heights $0$ and $2$, and all the quantities in~\eqref{eq:thmA} equal $3/2$, whereas~\eqref{eq:intro-pegoraro-bound} gives the bound $2$. The lower bound is visible on the barcodes: at cost smaller than $3/2$ the bars of lengths $8$ and $3$ can neither be left unmatched nor be matched to the essential bar, and $P_4(T)$ has a single finite bar to offer.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.30cm,>=Stealth,every node/.style={font=\small}]
\begin{scope}
\node[font=\small] at (1.5,14.4) {$T$};
\draw[very thick,blue!65!black] (0,0)--(0,10)--(3,10);
\draw[very thick,blue!65!black] (1,2)--(1,10);
\draw[very thick,red!70!black] (2,7)--(2,10) (3,9)--(3,10);
\draw[very thick,blue!65!black,->] (1.5,10)--(1.5,12.6);
\foreach \x/\y in {0/0,1/2,2/7,3/9}{\fill (\x,\y) circle (1.5pt);\node[below] at (\x,\y) {$\y$};}
\fill (1.5,10) circle (1.5pt);\node[above right] at (1.5,10) {$10$};
\node[red!70!black,right] at (2,8.2) {$3$};
\node[red!70!black,right] at (3,9.5) {$1$};
\end{scope}
\draw[->,thick] (3.9,5.8)--(5.3,5.8) node[midway,above] {$\eps=4$};
\begin{scope}[xshift=6.2cm]
\node[font=\small] at (1,14.4) {$P_4(T)$};
\draw[very thick,blue!65!black] (0,0)--(0,10)--(2,10)--(2,2);
\draw[very thick,blue!65!black,->] (1,10)--(1,12.6);
\foreach \x/\y in {0/0,2/2}{\fill (\x,\y) circle (1.5pt);\node[below] at (\x,\y) {$\y$};}
\fill (1,10) circle (1.5pt);\node[above right] at (1,10) {$10$};
\end{scope}
\end{tikzpicture}
\caption{The example of Section~\ref{subsec:intro-example}. Vertical positions are heights. The two branches removed at threshold $4$ are drawn in red, with the lengths $1$ and $3$ of their bars; the largest of them is $r_4(T)=3$, and every quantity in~\eqref{eq:thmA} equals $3/2$.}
\label{fig:example}
\end{figure}

\section{Merge trees, shifts and interleavings}
\label{sec:trees}

This section fixes the combinatorial and the metric model of a merge tree and proves the elementary facts about shifts that are used throughout. The model is the one of~\cite{pegoraro2025}, written with explicit coordinates so that every point of the metric tree is a pair formed by a vertex and a height.

\subsection{Finite merge trees and their realizations}
\label{subsec:trees-def}

A merge tree is first a finite combinatorial object; its realization replaces each edge by an interval of heights and adds an unbounded ray above the root.

\begin{definition}[Finite merge tree]
\label{def:merge-tree}
A \emph{finite merge tree} $(T,f)$ consists of a finite rooted tree $T$ with nonempty vertex set $V_T$ and root $\rho_T$, and of a function $f\colon V_T\to\R$, the \emph{height}, such that
\begin{enumerate}
\item $f(v)<f(\fa_T(v))$ for every vertex $v\ne\rho_T$, where $\fa_T(v)$ is the father of $v$;
\item no vertex of $T$ has exactly one child.
\end{enumerate}
The vertices without children are the \emph{leaves} and form the set $L(T)$. For $u,v\in V_T$ write $u\le v$ if $v$ lies on the path from $u$ to $\rho_T$; this is a partial order with greatest element $\rho_T$, in which the vertices above a given one are totally ordered. Every nonempty set $A\subseteq V_T$ has a least upper bound, the \emph{least common ancestor} $\LCA_T(A)$, and $\LCA_T(u,v)$ stands for $\LCA_T(\{u,v\})$. The tree with a single vertex is allowed; its only vertex is both the root and a leaf.
\end{definition}

The function $f$ is not assumed to be injective. Definition~3 of~\cite{pegoraro2025} asks that the root have at least two children and Assumption~(G) there asks that $f$ be injective; the trees of~\cite{pegoraro2025} that satisfy condition~(ii) are thus the finite merge trees with at least two leaves and injective heights. Condition~(ii) is not stated in~\cite{pegoraro2025}, but it cannot be omitted, see Example~\ref{ex:unary}. The one-vertex tree is added because pruning may remove all leaves but one.

\begin{definition}[Realization]
\label{def:realization}
Let $(T,f)$ be a finite merge tree. For $v\in V_T$ put $f^+(v)=f(\fa_T(v))$ if $v\ne\rho_T$ and $f^+(\rho_T)=+\infty$. The \emph{realization} of $(T,f)$ is the set
\[
 \bT=\{(v,t): v\in V_T,\ f(v)\le t<f^+(v)\},
\]
with the \emph{height} $f(v,t)=t$ and the relation $(u,s)\le(v,t)$ if and only if $u\le v$ in $V_T$ and $s\le t$. A vertex $v$ is identified with the point $(v,f(v))$, and for $x=(v,t)\in\bT$ the vertex $\fl{x}=v$ is called the \emph{base} of $x$. For $x\in\bT$ write $\up x=\{y\in\bT:y\ge x\}$, $\dn x=\{y\in\bT:y\le x\}$ and $L(x)=\{u\in L(T):u\le x\}$.
\end{definition}

The point $(v,t)$ is the point at height $t$ of the edge that joins $v$ to its father, or of the ray above the root if $v=\rho_T$. The next lemma collects the order-theoretic properties of $\bT$.

\begin{lemma}[Order structure]
\label{lem:order}
Let $(T,f)$ be a finite merge tree.
\begin{enumerate}
\item\label{order:po} The relation $\le$ is a partial order on $\bT$ that extends the order of $V_T$, and $x<y$ implies $f(x)<f(y)$.
\item\label{order:chain} For every $x\in\bT$ the set $\up x$ is totally ordered, and $f$ restricts to a bijection from $\up x$ onto $[f(x),+\infty)$.
\item\label{order:join} Any two points $x,y\in\bT$ have a least common upper bound $x\vee y$. If $x$ and $y$ are comparable, it is the larger of the two; otherwise it is the vertex $\LCA_T(\fl{x},\fl{y})$, and it is strictly above both $x$ and $y$.
\item\label{order:leaves} For every $x\in\bT$, $L(x)=L(\fl{x})\ne\emptyset$. If $x$ and $y$ are incomparable, then $L(x)\cap L(y)=\emptyset$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{order:po} Reflexivity and transitivity are inherited from $V_T$ and $\R$. If $(u,s)\le(v,t)\le(u,s)$, then $u=v$ and $s=t$. For vertices, $(u,f(u))\le(v,f(v))$ means $u\le v$ and $f(u)\le f(v)$, and the second condition follows from the first, so the order extends that of $V_T$. Let $(u,s)<(v,t)$. If $u=v$, then $s<t$. If $u<v$, then $\fa_T(u)\le v$ and $s<f^+(u)=f(\fa_T(u))\le f(v)\le t$.

\ref{order:chain} Let $x=(u,s)$ and let $u=u_0<u_1<\dots<u_k=\rho_T$ be the vertices above $u$, so that $u_{i+1}=\fa_T(u_i)$. The intervals $[f(u_i),f^+(u_i))$, $0\le i\le k$, are consecutive and their union is $[f(u),+\infty)$. A point $(v,t)$ belongs to $\up x$ if and only if $v=u_i$ for some $i$ and $t\ge s$; hence for each $t\ge s$ there is exactly one point of $\up x$ at height $t$, namely $(u_i,t)$ with $f(u_i)\le t<f^+(u_i)$. If $(u_i,t)$ and $(u_j,t')$ are in $\up x$ and $t\le t'$, then $i\le j$, so $(u_i,t)\le(u_j,t')$.

\ref{order:join} Let $x=(u,s)$ and $y=(v,t)$. If $u=v$, the two points are comparable. If $u<v$, then $s<f^+(u)\le f(v)\le t$, so $x<y$; symmetrically if $v<u$. In these cases the larger point is the least common upper bound. Otherwise $u$ and $v$ are incomparable vertices and so are $x$ and $y$. Let $c=\LCA_T(u,v)$, a vertex with $c>u$ and $c>v$. A point $(a,h)$ is a common upper bound of $x$ and $y$ if and only if $a\ge u$, $a\ge v$, $h\ge s$ and $h\ge t$. The first two conditions say $a\ge c$, and they imply the last two because $h\ge f(a)\ge f(c)\ge f^+(u)>s$ and likewise $h>t$. Hence the common upper bounds are the points of $\up c$, the least one is $c=(c,f(c))$, and $f(c)>\max\{s,t\}$.

\ref{order:leaves} A leaf $u$ satisfies $u\le(v,t)$ if and only if $u\le v$, because $f(u)\le f(v)\le t$ is then automatic. Thus $L(x)=L(\fl{x})$, and this set is not empty since every vertex of a finite rooted tree has a leaf below it. If $u\in L(x)\cap L(y)$, then $x$ and $y$ belong to the chain $\up u$ and are comparable.
\end{proof}

A totally ordered subset of $\bT$ is called a \emph{chain}; by~\ref{order:chain} every set $\up x$ is a chain. When $x$ and $y$ are vertices, $x\vee y=\LCA_T(x,y)$, and for a nonempty set $A$ of vertices $\LCA_T(A)$ is obtained by applying $\vee$ repeatedly.

\subsection{Shifts, the metric and ascending paths}
\label{subsec:trees-shifts}

The shifts move a point upwards along the unique ascending path that starts from it. They are the structure maps $s^k_T$ of~\cite{pegoraro2025}; the letter $\sigma$ is used here to keep $s$ and $t$ free for real parameters.

\begin{definition}[Shift and metric]
\label{def:shift}
For $x\in\bT$ and $t\ge0$, the \emph{shift} $\sigma_T^t(x)$ is the unique point of $\up x$ at height $f(x)+t$, which exists by Lemma~\ref{lem:order}\ref{order:chain}. The \emph{metric} of $\bT$ is
\[
 d_T(x,y)=2f(x\vee y)-f(x)-f(y),\qquad x,y\in\bT .
\]
\end{definition}

\begin{lemma}[Properties of shifts and of the metric]
\label{lem:shift}
Let $(T,f)$ and $(G,g)$ be finite merge trees, $x,y\in\bT$ and $s,t\ge0$.
\begin{enumerate}
\item\label{shift:semigroup} $\sigma_T^0(x)=x$ and $\sigma_T^s\sigma_T^t=\sigma_T^{s+t}$. Moreover $x\le y$ if and only if $y=\sigma_T^{f(y)-f(x)}(x)$ and $f(y)\ge f(x)$, and $x\le y$ implies $\sigma_T^t(x)\le\sigma_T^t(y)$.
\item\label{shift:metric} $d_T$ is a metric on $\bT$, and $|f(x)-f(y)|\le d_T(x,y)$.
\item\label{shift:lipschitz} Let $c\in\R$ and let $F\colon\bT\to\bG$ be a map such that $g(F(z))=f(z)+c$ for all $z$ and such that $z\le z'$ implies $F(z)\le F(z')$. Then $d_G(F(x),F(y))\le d_T(x,y)$. In particular $d_T(\sigma_T^t(x),\sigma_T^t(y))\le d_T(x,y)$.
\item\label{shift:path} $d_T(\sigma_T^s(x),\sigma_T^t(x))=|s-t|$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{shift:semigroup} The point $x$ is the point of $\up x$ at height $f(x)$. The point $\sigma_T^s\sigma_T^t(x)$ lies in $\up\sigma_T^t(x)\subseteq\up x$ at height $f(x)+t+s$, hence equals $\sigma_T^{s+t}(x)$ by uniqueness. If $x\le y$, then $y\in\up x$ and $f(y)\ge f(x)$ by Lemma~\ref{lem:order}\ref{order:po}, so $y$ is the point of $\up x$ at height $f(y)$; the converse is clear since $\sigma_T^{f(y)-f(x)}(x)\in\up x$. Finally let $x\le y$. Both $\sigma_T^t(x)$ and $\sigma_T^t(y)$ lie in the chain $\up x$, at heights $f(x)+t\le f(y)+t$; a point of a chain at a height not larger than that of another one is below it, by Lemma~\ref{lem:order}\ref{order:po}.

\ref{shift:metric} Since $f(x\vee y)\ge\max\{f(x),f(y)\}$, the number $d_T(x,y)$ is at least $|f(x)-f(y)|\ge0$, and it vanishes only if $f(x\vee y)=f(x)=f(y)$, that is, $x=x\vee y=y$. Symmetry is clear. For the triangle inequality let $z\in\bT$; the claim $d_T(x,z)\le d_T(x,y)+d_T(y,z)$ is equivalent to
\[
 f(x\vee z)+f(y)\le f(x\vee y)+f(y\vee z).
\]
The points $x\vee y$ and $y\vee z$ belong to the chain $\up y$. If $x\vee y\le y\vee z$, then $y\vee z$ is above $x$ and $z$, hence $x\vee z\le y\vee z$ and $f(x\vee z)\le f(y\vee z)$, while $f(y)\le f(x\vee y)$. If $y\vee z\le x\vee y$, exchange the roles of $x$ and $z$.

\ref{shift:lipschitz} Since $x\le x\vee y$ and $y\le x\vee y$, the point $F(x\vee y)$ is above $F(x)$ and $F(y)$, so $F(x)\vee F(y)\le F(x\vee y)$ and $g(F(x)\vee F(y))\le f(x\vee y)+c$. Therefore
\[
 d_G(F(x),F(y))=2g(F(x)\vee F(y))-f(x)-f(y)-2c\le2f(x\vee y)-f(x)-f(y)=d_T(x,y).
\]
The last assertion is the case $F=\sigma_T^t$, $c=t$, which is order preserving by~\ref{shift:semigroup}.

\ref{shift:path} If $s\le t$, then $\sigma_T^s(x)\le\sigma_T^t(x)$, their least common upper bound is $\sigma_T^t(x)$, and $d_T=2(f(x)+t)-(f(x)+s)-(f(x)+t)=t-s$.
\end{proof}

From now on $\bT$ carries the topology of the metric $d_T$, which is the shortest-path metric of~\cite[Definition~5]{pegoraro2025}. The next two lemmas say that the only continuous way of moving upwards at unit speed is to follow the shifts.

\begin{lemma}[Local uniqueness of ascent]
\label{lem:local-ascent}
Let $q=(v,t)\in\bT$ and $\theta(q)=f^+(v)-t\in(0,+\infty]$. If $x\in\bT$ satisfies $f(x)\ge f(q)$ and $d_T(q,x)<\theta(q)$, then $x=\sigma_T^{f(x)-f(q)}(q)$.
\end{lemma}

\begin{proof}
Suppose first that $q$ and $x$ are comparable. Since $x<q$ would give $f(x)<f(q)$, necessarily $q\le x$, and the claim is Lemma~\ref{lem:shift}\ref{shift:semigroup}. Suppose now that they are incomparable. By Lemma~\ref{lem:order}\ref{order:join}, $c=q\vee x$ is a vertex with $c>q$. Its base is not $v$, because $(v,f(v))\le(v,t)=q$; hence $c>v$ in $V_T$, so $c\ge\fa_T(v)$ and $f(c)\ge f^+(v)$. Then
\[
 d_T(q,x)=\bigl(f(c)-f(q)\bigr)+\bigl(f(c)-f(x)\bigr)\ge f(c)-t\ge f^+(v)-t=\theta(q),
\]
contrary to the hypothesis.
\end{proof}

\begin{lemma}[Ascending paths are shifts]
\label{lem:ascending}
Let $a\le b$ be real numbers and let $\gamma\colon[a,b]\to\bT$ be a continuous map such that $f(\gamma(t))=f(\gamma(a))+t-a$ for all $t\in[a,b]$. Then $\gamma(t)=\sigma_T^{t-a}(\gamma(a))$ for all $t\in[a,b]$.
\end{lemma}

\begin{proof}
Let $\gamma_0(t)=\sigma_T^{t-a}(\gamma(a))$; it is continuous by Lemma~\ref{lem:shift}\ref{shift:path}. The set $J=\{t\in[a,b]:\gamma(t)=\gamma_0(t)\}$ contains $a$ and is closed, because $\gamma$ and $\gamma_0$ are continuous maps into a metric space. Let $t_0=\max J$ and suppose $t_0<b$. Put $q=\gamma(t_0)$. By continuity there is $\omega>0$ with $t_0+\omega\le b$ and $d_T(q,\gamma(t))<\theta(q)$ for all $t\in[t_0,t_0+\omega]$. For such $t$, $f(\gamma(t))=f(q)+t-t_0\ge f(q)$, and Lemma~\ref{lem:local-ascent} gives
\[
 \gamma(t)=\sigma_T^{t-t_0}(q)=\sigma_T^{t-t_0}\sigma_T^{t_0-a}(\gamma(a))=\gamma_0(t).
\]
Thus $t_0+\omega\in J$, contradicting the choice of $t_0$. Hence $t_0=b$, and since the same argument applies to every interval $[a,b']$ with $a\le b'\le b$, $J=[a,b]$.
\end{proof}

\begin{corollary}[Height-shifting maps]
\label{cor:height-shifting}
Let $(T,f)$ and $(G,g)$ be finite merge trees, let $c\ge0$ and let $F\colon\bT\to\bG$ be a continuous map with $g\circ F=f+c$. Then $F\circ\sigma_T^t=\sigma_G^t\circ F$ for every $t\ge0$, the map $F$ is order preserving, and $d_G(F(x),F(y))\le d_T(x,y)$ for all $x,y\in\bT$.
\end{corollary}

\begin{proof}
Fix $x\in\bT$ and $t\ge0$. The map $\gamma\colon[0,t]\to\bG$, $\gamma(s)=F(\sigma_T^s(x))$, is continuous and $g(\gamma(s))=f(x)+s+c=g(\gamma(0))+s$. By Lemma~\ref{lem:ascending} applied in $\bG$, $F(\sigma_T^t(x))=\gamma(t)=\sigma_G^t(F(x))$. If $x\le y$, then $y=\sigma_T^{f(y)-f(x)}(x)$ and $F(y)=\sigma_G^{f(y)-f(x)}(F(x))\ge F(x)$. The last assertion is Lemma~\ref{lem:shift}\ref{shift:lipschitz}.
\end{proof}

\subsection{Interleavings}
\label{subsec:trees-interleavings}

The interleaving distance is defined as in~\cite{morozov2013} and~\cite[Definition~6]{pegoraro2025}, for realizations of finite merge trees.

\begin{definition}[Interleaving distance]
\label{def:interleaving}
Let $(T,f)$ and $(G,g)$ be finite merge trees and $\delta\ge0$. A \emph{$\delta$-interleaving} between $T$ and $G$ is a pair of continuous maps $\alpha\colon\bT\to\bG$ and $\beta\colon\bG\to\bT$ such that
\begin{enumerate}
\item[\textup{(I1)}] $g\circ\alpha=f+\delta$ and $f\circ\beta=g+\delta$;
\item[\textup{(I2)}] $\beta\circ\alpha=\sigma_T^{2\delta}$ and $\alpha\circ\beta=\sigma_G^{2\delta}$.
\end{enumerate}
The \emph{interleaving distance} $\dI(T,G)$ is the infimum of the numbers $\delta\ge0$ for which a $\delta$-interleaving exists.
\end{definition}

The identity maps form a $0$-interleaving of $T$ with itself. The triangle inequality is the only general property of $\dI$ used below; its short proof is included because it rests on Corollary~\ref{cor:height-shifting}.

\begin{lemma}[Composition of interleavings]
\label{lem:triangle}
Let $T$, $G$, $H$ be finite merge trees. If $(\alpha,\beta)$ is a $\delta$-interleaving between $T$ and $G$ and $(\alpha',\beta')$ is a $\delta'$-interleaving between $G$ and $H$, then $(\alpha'\alpha,\beta\beta')$ is a $(\delta+\delta')$-interleaving between $T$ and $H$. Consequently $\dI(T,H)\le\dI(T,G)+\dI(G,H)$.
\end{lemma}

\begin{proof}
The compositions are continuous and raise heights by $\delta+\delta'$. By (I2) for the second pair and Corollary~\ref{cor:height-shifting} applied to $\beta$,
\[
 \beta\beta'\alpha'\alpha=\beta\,\sigma_G^{2\delta'}\alpha=\sigma_T^{2\delta'}\beta\alpha=\sigma_T^{2\delta'}\sigma_T^{2\delta}=\sigma_T^{2(\delta+\delta')},
\]
and symmetrically $\alpha'\alpha\beta\beta'=\alpha'\sigma_G^{2\delta}\beta'=\sigma_H^{2\delta}\alpha'\beta'=\sigma_H^{2(\delta+\delta')}$. Taking infima over $\delta$ and $\delta'$ gives the inequality.
\end{proof}

\subsection{Subtrees spanned by sets of leaves}
\label{subsec:trees-spanned}

All the trees obtained from $T$ by pruning are of one type: they are spanned by a set of leaves of $T$. Their realizations are subsets of $\bT$, which makes it possible to compare them with $T$ inside one space.

\begin{definition}[Spanned subtree]
\label{def:spanned}
Let $(T,f)$ be a finite merge tree and let $R\subseteq L(T)$ be nonempty. Put
\[
 \bT_R=\bigcup_{u\in R}\up u\subseteq\bT,
 \qquad
 V_R=R\cup\{u\vee u': u,u'\in R,\ u\ne u'\}\subseteq V_T .
\]
The \emph{subtree of $T$ spanned by $R$} is the pair $(T_R,f|_{V_R})$, where $T_R$ has vertex set $V_R$, its root is the greatest element of $V_R$, and the father of any other $v\in V_R$ is the least element of $V_R$ strictly above $v$.
\end{definition}

\begin{lemma}[Spanned subtrees are merge trees]
\label{lem:spanned}
Let $(T,f)$ be a finite merge tree and $R\subseteq L(T)$ nonempty.
\begin{enumerate}
\item\label{spanned:closed} $V_R$ is closed under $\vee$, and for every $y\in\bT_R$ the set $V_R\cap\dn y$ has a greatest element.
\item\label{spanned:tree} $(T_R,f|_{V_R})$ is a finite merge tree, its order is the restriction of the order of $V_T$, its set of leaves is $R$, and $\LCA_{T_R}(A)=\LCA_T(A)$ for every nonempty $A\subseteq V_R$.
\item\label{spanned:real} The map $j(v,t)=\sigma_T^{t-f(v)}(v)$ is a bijection from the realization of $T_R$ onto $\bT_R$ that preserves heights, and $j(x)\le j(x')$ if and only if $x\le x'$. Under this identification the shifts, the operation $\vee$ and the metric of the realization of $T_R$ are the restrictions of those of $\bT$, and $\bT_R$ is closed under $\sigma_T^t$ and under $\vee$.
\item\label{spanned:removal} If $x\in L(T)$, $T$ has at least two leaves and $R=L(T)\setminus\{x\}$, then $V_R=V_T\setminus\{x\}$ if $p=\fa_T(x)$ has at least three children, and $V_R=V_T\setminus\{x,p\}$ if $p$ has exactly two children; in both cases $\bT_R=\bT\setminus\{(x,t):f(x)\le t<f(p)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{spanned:closed} Every element of $V_R$ has an element of $R$ below it. Let $a,a'\in V_R$ be incomparable and choose $u,u'\in R$ with $u\le a$ and $u'\le a'$. Then $u\vee u'\le a\vee a'$. The points $u\vee u'$ and $a$ lie in the chain $\up u$; if $u\vee u'<a$, then $u'<a$, so $a$ and $a'$ lie in the chain $\up u'$ and are comparable, a contradiction. Hence $a\le u\vee u'$, likewise $a'\le u\vee u'$, and $a\vee a'=u\vee u'\in V_R$ (note that $u\ne u'$, since otherwise $a$ and $a'$ would be comparable). If $a$ and $a'$ are comparable, $a\vee a'\in\{a,a'\}$. Let now $y\in\bT_R$. The set $V_R\cap\dn y$ is finite, it is not empty because $y\in\up u$ for some $u\in R$, and it is closed under $\vee$ because the least common upper bound of two points below $y$ is below $y$. The $\vee$ of all its elements is its greatest element.

\ref{spanned:tree} By~\ref{spanned:closed}, $V_R$ has a greatest element $m$, the $\vee$ of all its elements. For $v\in V_R\setminus\{m\}$ the set of elements of $V_R$ strictly above $v$ is a nonempty subset of the chain $\up v$, so it has a least element; this defines the father $\fa_R(v)$ and a rooted tree on $V_R$ in which $u$ is below $v$ exactly when $u\le v$ in $V_T$. Heights increase strictly along edges by Lemma~\ref{lem:order}\ref{order:po}. An element of $R$ is a leaf of $T$, so nothing is below it; an element $b\in V_R\setminus R$ is of the form $u\vee u'$ with $u\ne u'$ in $R$, so it has elements of $V_R$ strictly below it. Hence the leaves of $T_R$ are the elements of $R$. Let $b=u\vee u'\in V_R\setminus R$. By Lemma~\ref{lem:order}\ref{order:join}, $b=\LCA_T(u,u')$, so $u$ and $u'$ lie below two different children $c,c'$ of $b$ in $T$. By~\ref{spanned:closed}, $V_R\cap\dn c$ and $V_R\cap\dn c'$ have greatest elements $m_c$ and $m_{c'}$; they are different because $c$ and $c'$ are incomparable. An element of $V_R$ strictly above $m_c$ lies in the chain $\up m_c$, which passes through $c$ and then $b$; it is not below $c$ by maximality of $m_c$, so it is at least $b$. Thus $\fa_R(m_c)=b$, likewise $\fa_R(m_{c'})=b$, and $b$ has at least two children in $T_R$. This proves that $T_R$ is a finite merge tree. Finally, for a nonempty $A\subseteq V_R$, the vertex $\LCA_T(A)$ is the $\vee$ of the elements of $A$, which belongs to $V_R$ by~\ref{spanned:closed}; being the least upper bound of $A$ in $V_T$, it is also the least upper bound in $V_R$.

\ref{spanned:real} Write $f_R^+(v)=f(\fa_R(v))$ for $v\ne m$ and $f_R^+(m)=+\infty$. Let $(v,t)$ be a point of the realization of $T_R$, so $v\in V_R$ and $f(v)\le t<f_R^+(v)$. Then $j(v,t)\in\up v\subseteq\bT_R$ and $f(j(v,t))=t$. We claim that $v$ is the greatest element of $V_R\cap\dn j(v,t)$. Indeed, let $a\in V_R$ with $a\le j(v,t)$. Then $a\vee v\in V_R$ and $a\vee v\le j(v,t)$; if $a\vee v>v$, then $a\vee v\ge\fa_R(v)$ and $t=f(j(v,t))\ge f(a\vee v)\ge f_R^+(v)$, which is false. So $a\vee v=v$ and $a\le v$. The claim shows that $j$ is injective: $j(v,t)$ determines $t$ as its height and $v$ as the greatest element of $V_R$ below it. For surjectivity let $y\in\bT_R$ and let $v$ be the greatest element of $V_R\cap\dn y$, which exists by~\ref{spanned:closed}. Then $y=\sigma_T^{f(y)-f(v)}(v)$, and $f(y)<f_R^+(v)$: otherwise $v\ne m$ and $\fa_R(v)$ would be a point of the chain $\up v$ of height at most $f(y)$, hence below $y$, contradicting the choice of $v$. So $y=j(v,f(y))$. For the order, let $(u,s)$ and $(v,t)$ be points of the realization of $T_R$. If $u\le v$ and $s\le t$, then $j(u,s)$ and $j(v,t)$ lie in the chain $\up u$ at heights $s\le t$, so $j(u,s)\le j(v,t)$. Conversely, if $j(u,s)\le j(v,t)$, then $s\le t$ and $u\le j(v,t)$, so $u\le v$ by the claim. Since $j$ is an isomorphism of ordered sets that preserves heights, and shifts, least common upper bounds and the metric are defined from the order and the height alone, they correspond under $j$ once it is known that $\bT_R$ is closed under $\sigma_T^t$ and $\vee$ in $\bT$. The first holds because $\bT_R$ is a union of sets $\up u$; the second because $x\vee y\in\up x\subseteq\bT_R$ for $x,y\in\bT_R$.

\ref{spanned:removal} Let $R=L(T)\setminus\{x\}$ and $p=\fa_T(x)$. A vertex $c\ne x$ has a leaf of $R$ below it: either $c$ is a leaf, and then $c\in R$, or $c$ has at least two children and therefore at least two leaves below it, one of which is not $x$. In particular every leaf other than $x$ is in $R\subseteq V_R$. Let $v\notin\{x,p\}$ be a vertex which is not a leaf. It has at least two children, none of them equal to $x$; choosing leaves $u,u'\in R$ below two different children gives $v=u\vee u'\in V_R$. If $p$ has at least three children, two of them differ from $x$ and the same argument gives $p\in V_R$. If $p$ has exactly two children $x$ and $c$, every leaf of $R$ below $p$ is below $c$, so the $\vee$ of two of them is at most $c$, and $p\notin V_R$. Finally $x\notin V_R$, because the elements of $V_R$ are leaves of $R$ or have at least two leaves of $R$ below them. For the realizations, a point $(v,t)$ lies in $\bT_R$ if and only if some leaf of $R$ is below $v$, that is, if and only if $v\ne x$.
\end{proof}

From now on the realization of $T_R$ is identified with $\bT_R\subseteq\bT$ through $j$. Part~\ref{spanned:removal} says that $T_{L(T)\setminus\{x\}}$ is obtained from $T$ by deleting the leaf $x$ and, if the father of $x$ is left with a single child, by deleting the father and attaching that child to the grandfather; when the father is the root, the child becomes the new root.

The spanning construction is transitive: if $R'\subseteq R\subseteq L(T)$ are nonempty, then the subtree of $T_R$ spanned by $R'$ is $T_{R'}$. Indeed, by Lemma~\ref{lem:spanned}\ref{spanned:tree} the operation $\vee$ and the order of $T_R$ are those of $T$, so the two constructions produce the same vertex set, the same fathers and the same heights.

\section{Elder orders, bars and the bottleneck distance}
\label{sec:elder}

The barcode of a merge tree is described here by the elder rule, in a form that makes sense for arbitrary heights: when several leaves have the same height an auxiliary total order decides which of them is the elder, and the resulting multiset of bars does not depend on that choice.

\subsection{Elder orders and merge vertices}
\label{subsec:elder-orders}

The elder rule assigns to each leaf the segment of its ascending path along which it is the eldest leaf below the current point.

\begin{definition}[Elder order]
\label{def:elder}
Let $(T,f)$ be a finite merge tree. An \emph{elder order} on $T$ is a total order $\elder$ on $L(T)$ such that $f(u)<f(v)$ implies $u\elder v$. Write $u\preceq v$ if $u\elder v$ or $u=v$. For $x\in\bT$, the \emph{elder leaf} $e(x)=e_\elder(x)$ is the $\elder$-least element of $L(x)$, and $v_0=e(\rho_T)$, the $\elder$-least leaf of $T$, is the \emph{eldest leaf}.
\end{definition}

Elder orders exist, and there is exactly one if and only if the heights of the leaves are pairwise distinct. The elder order is fixed in the following two lemmas.

\begin{lemma}[The elder leaf]
\label{lem:elder}
Let $\elder$ be an elder order on $(T,f)$.
\begin{enumerate}
\item\label{elder:height} For every $x\in\bT$, $e(x)=e(\fl{x})$ and $f(e(x))=\min\{f(u):u\in L(x)\}=\min\{f(y):y\le x\}$.
\item\label{elder:monotone} If $x\le y$, then $e(y)\preceq e(x)$; if moreover $e(y)\le x$, then $e(x)=e(y)$.
\item\label{elder:segment} Let $v$ be a leaf and $E_v=\{y\in\up v:e(y)=v\}$. If $v=v_0$, then $E_v=\up v$. If $v\ne v_0$, there is a unique vertex $\mu(v)>v$ such that $E_v=\{y\in\up v:y<\mu(v)\}$, and $e(\mu(v))\elder v$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{elder:height} $L(x)=L(\fl{x})$ by Lemma~\ref{lem:order}\ref{order:leaves}. If some $u\in L(x)$ had $f(u)<f(e(x))$, then $u\elder e(x)$, contradicting the choice of $e(x)$; so $f(e(x))$ is the least height of a leaf below $x$. Every $y\le x$ has a leaf $u\le y$, and then $u\in L(x)$ and $f(u)\le f(y)$; so the least height of a point below $x$ is attained at a leaf.

\ref{elder:monotone} If $x\le y$, then $L(x)\subseteq L(y)$, so the $\elder$-least element of $L(y)$ precedes or equals that of $L(x)$. If $e(y)\in L(x)$, it is the $\elder$-least element of the smaller set as well.

\ref{elder:segment} Since $L(v)=\{v\}$, $v\in E_v$. If $y\in E_v$ and $v\le y'\le y$, then $e(y)=v\le y'$ and~\ref{elder:monotone} gives $e(y')=e(y)=v$; thus $E_v$ is closed downwards in the chain $\up v$. If $v=v_0$ and $y\ge v_0$, then $v_0\in L(y)$ is the $\elder$-least of all leaves, so $e(y)=v_0$. Let $v\ne v_0$ and let $v=u_0<u_1<\dots<u_k=\rho_T$ be the vertices above $v$. Here $e(u_0)=v$ and $e(u_k)=v_0\ne v$; let $j\ge1$ be the least index with $e(u_j)\ne v$. Then $e(u_i)=v$ for $i<j$, and $e(u_i)\ne v$ for $i\ge j$ because $E_v$ is closed downwards. A point $y\in\up v$ has base $u_i$ for some $i$ and $e(y)=e(u_i)$ by~\ref{elder:height}; hence $y\in E_v$ if and only if $i<j$, that is, if and only if $f(y)<f(u_j)$, that is, if and only if $y<u_j$. Put $\mu(v)=u_j$. It is unique, because two different points $m<m'$ of the chain $\up v$ define different sets $\{y<m\}\not\ni m$ and $\{y<m'\}\ni m$. Finally $e(\mu(v))\preceq e(v)=v$ by~\ref{elder:monotone} and $e(\mu(v))\ne v$.
\end{proof}

\begin{definition}[Bars]
\label{def:bars}
Let $\elder$ be an elder order on $(T,f)$. For a leaf $v\ne v_0$, the vertex $\mu(v)=\mu_\elder(v)$ of Lemma~\ref{lem:elder}\ref{elder:segment} is the \emph{merge vertex} of $v$, the interval $I_v=[f(v),f(\mu(v)))$ is its \emph{bar} and $\ell(v)=f(\mu(v))-f(v)>0$ is its \emph{persistence}. For the eldest leaf, $I_{v_0}=[f(v_0),+\infty)$ and $\ell(v_0)=+\infty$. The \emph{barcode} is the multiset $\cB^\elder(T)=\{I_v:v\in L(T)\}$; its sub-multiset of bounded intervals is $\cB_0^\elder(T)=\{I_v:v\ne v_0\}$, and $I_{v_0}$ is the \emph{essential bar}. The length of a bar $I=[b,d)$ is $\ell(I)=d-b$.
\end{definition}

\begin{lemma}[Three inequalities]
\label{lem:three}
Let $\elder$ be an elder order on $(T,f)$.
\begin{enumerate}
\item\label{three:terminal} If $v\ne v_0$ is a leaf, then $\mu(v)\ge\fa_T(v)$ and $\ell(v)\ge f(\fa_T(v))-f(v)$.
\item\label{three:dominance} Let $x\in\bT$ and $u\in L(x)$ with $u\ne e(x)$. Then $u\ne v_0$, $\mu(u)\le x$ and
\[
 \ell(u)\le f(x)-f(u)\le f(x)-f(e(x))<\ell(e(x)).
\]
\item\label{three:separation} Let $u\elder v$ be two different leaves. Then $\mu(v)\le u\vee v$ and
\[
 f(u\vee v)-\max\{f(u),f(v)\}\ge\ell(v).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{three:terminal} $\mu(v)$ is a vertex strictly above $v$.

\ref{three:dominance} The point $x$ belongs to $\up u$ and not to $E_u$. Hence $E_u\ne\up u$, so $u\ne v_0$, and $x$ is not strictly below $\mu(u)$; as both lie in the chain $\up u$, $\mu(u)\le x$. This gives $\ell(u)=f(\mu(u))-f(u)\le f(x)-f(u)$. Next $f(e(x))\le f(u)$ by Lemma~\ref{lem:elder}\ref{elder:height}. Finally let $v=e(x)$, so that $x\in E_v$. If $v=v_0$, then $\ell(v)=+\infty$. Otherwise $x<\mu(v)$, so $f(x)<f(\mu(v))$ and $f(x)-f(v)<\ell(v)$.

\ref{three:separation} The leaf $u$ lies below $u\vee v$, so $e(u\vee v)\preceq u\elder v$ and $e(u\vee v)\ne v$. By~\ref{three:dominance} applied to $x=u\vee v$ and the leaf $v$, $\mu(v)\le u\vee v$ and $f(u\vee v)-f(v)\ge\ell(v)$. Since $u\elder v$ excludes $f(v)<f(u)$, $\max\{f(u),f(v)\}=f(v)$.
\end{proof}

\subsection{Independence of the elder order}
\label{subsec:elder-independence}

Different elder orders may assign different bars to individual leaves of the same height, but the multiset of bars is the same. The proof identifies the number of bars containing a given interval with a quantity defined without any order.

\begin{proposition}[Rank formula]
\label{prop:rank}
Let $\elder$ be an elder order on $(T,f)$ and let $s\le t$ be real numbers. The number of bars $[b,d)\in\cB^\elder(T)$ with $b\le s$ and $t<d$ equals the number of points $y\in\bT$ with $f(y)=t$ and $\min\{f(z):z\le y\}\le s$. Consequently $\cB^\elder(T)$ does not depend on the elder order.
\end{proposition}

\begin{proof}
Let $A_t$ be the set of leaves $v$ with $f(v)\le t$ and, if $v\ne v_0$, $t<f(\mu(v))$; let $Y_t$ be the set of points of $\bT$ at height $t$. For $y\in Y_t$ the leaf $v=e(y)$ satisfies $y\in E_v$, hence $f(v)\le f(y)=t$ and, if $v\ne v_0$, $y<\mu(v)$ and $t<f(\mu(v))$; so $e$ maps $Y_t$ into $A_t$. Conversely, for $v\in A_t$ the point $\sigma_T^{t-f(v)}(v)$ lies in $\up v$ at a height smaller than $f(\mu(v))$ if $v\ne v_0$, so it belongs to $E_v$ by Lemma~\ref{lem:elder}\ref{elder:segment}; and it is the only point $y\in Y_t$ with $e(y)=v$, since such a point lies in $\up v$ at height $t$. Hence $e\colon Y_t\to A_t$ is a bijection. By Lemma~\ref{lem:elder}\ref{elder:height}, $f(e(y))=\min\{f(z):z\le y\}$, so the leaves $v\in A_t$ with $f(v)\le s$ correspond to the points $y\in Y_t$ with $\min\{f(z):z\le y\}\le s$. This is the stated equality.

Let now $\nu(s,t)$ denote the common value, which is defined without reference to $\elder$. It remains to see that a finite multiset $\mathfrak B$ of intervals $[b,d)$, $b<d\le+\infty$, is determined by the numbers $\nu(s,t)=\card{\{[b',d')\in\mathfrak B:b'\le s\le t<d'\}}$, $s\le t$. Fix $b<d\le+\infty$ and choose $\vartheta>0$ smaller than $(d-b)/2$ and than every positive difference between two finite elements of the set formed by $b$, $d$ and the endpoints of the intervals of $\mathfrak B$. If $d<+\infty$, then
\[
 \nu(b,d-\vartheta)-\nu(b-\vartheta,d-\vartheta)=\card{\{[b',d')\in\mathfrak B:b'=b,\ d'\ge d\}},
\]
because no endpoint lies in $(d-\vartheta,d)$ or in $(b-\vartheta,b)$, and likewise $\nu(b,d)-\nu(b-\vartheta,d)=\card{\{[b',d')\in\mathfrak B:b'=b,\ d'>d\}}$. The difference of the two numbers is the multiplicity of $[b,d)$ in $\mathfrak B$. If $d=+\infty$, the multiplicity of $[b,+\infty)$ is $\nu(b,t)-\nu(b-\vartheta,t)$ for any $t\ge b$ larger than all finite endpoints.
\end{proof}

By Proposition~\ref{prop:rank} the notations $\cB(T)$ and $\cB_0(T)$, without reference to an elder order, are justified, and so are $r_\eps(T)$ and $n_\tau(T)$ in~\eqref{eq:intro-r-N}. Each sublevel set $\{f\le t\}\subseteq\bT$ is the disjoint union of the sets $\dn y$, $f(y)=t$, so the right-hand side of the rank formula is the rank of the map induced on the sets of connected components by the inclusion $\{f\le s\}\subseteq\{f\le t\}$; in other words $\cB(T)$ is the barcode of the persistent homology of degree zero of the sublevel sets of $f$ on $\bT$, computed by the elder rule, see~\cite{morozov2013,beers2025}. This interpretation is not used in the proofs.

\begin{definition}[Retained leaves]
\label{def:retained}
Let $\elder$ be an elder order on $(T,f)$ and $\tau>0$. Put $R_\tau^\elder=\{v_0\}\cup\{v\in L(T):\ell(v)\ge\tau\}$, the set of leaves whose bars have length at least $\tau$. It has $n_\tau(T)$ elements.
\end{definition}

\subsection{The bottleneck distance}
\label{subsec:elder-bottleneck}

The bottleneck distance compares two barcodes through partial matchings; the definition is the usual one~\cite{cseh2007}, for finite multisets of half-open intervals.

\begin{definition}[Bottleneck distance]
\label{def:bottleneck}
Let $\mathfrak B=(I_i)_{i\in A}$ and $\mathfrak B'=(I'_j)_{j\in A'}$ be finite families of intervals $I_i=[b_i,d_i)$ and $I'_j=[b'_j,d'_j)$, with $b_i<d_i\le+\infty$ and $b'_j<d'_j\le+\infty$. A \emph{matching} is a bijection $M$ from a subset of $A$ onto a subset of $A'$. The cost of a matched pair $(i,M(i))$ is $\max\{|b_i-b'_{M(i)}|,|d_i-d'_{M(i)}|\}$, with the conventions $|{+\infty}-{+\infty}|=0$ and $|{+\infty}-d|=+\infty$ for $d$ finite; the cost of an unmatched interval $[b,d)$ of either family is $(d-b)/2$, which is $+\infty$ if $d=+\infty$. The cost of $M$ is the largest of these numbers, and $\dB(\mathfrak B,\mathfrak B')$ is the least cost of a matching.
\end{definition}

For barcodes of finite merge trees $\dB$ is finite, since each barcode has exactly one essential bar and these can be matched to each other.

\section{Couplings and their costs}
\label{sec:couplings}

This section recalls the couplings of~\cite{pegoraro2025}, their costs and the constrained couplings, in the notation of Section~\ref{sec:trees}, and determines exactly which couplings have a defined cost. Nothing from~\cite{pegoraro2025} beyond the definitions is used in the proofs.

\subsection{Couplings}
\label{subsec:couplings-def}

A coupling matches some vertices of one tree with vertices of the other one, compatibly with the two orders.

\begin{definition}[Coupling {\cite[Definition~8]{pegoraro2025}}]
\label{def:coupling}
Let $(T,f)$ and $(G,g)$ be finite merge trees. For $C\subseteq V_T\times V_G$ let $\pi_T(C)\subseteq V_T$ and $\pi_G(C)\subseteq V_G$ be its projections, and order $C$ by $(a,b)<(a',b')$ if $a<a'$ and $b<b'$. For $v\in V_T$ let $\Lambda_C^T(v)$ be the set of maximal elements of $\{a\in\pi_T(C):a<v\}$, and define $\Lambda_C^G$ in the same way. A \emph{coupling} between $T$ and $G$ is a nonempty set $C\subseteq V_T\times V_G$ such that
\begin{enumerate}
\item[\textup{(C1)}] $C$ has exactly one maximal element;
\item[\textup{(C2)}] the projections $C\to V_T$ and $C\to V_G$ are injective;
\item[\textup{(C3)}] for $(a,b),(a',b')\in C$, $a<a'$ if and only if $b<b'$;
\item[\textup{(C4)}] $\card{\Lambda_C^T(a)}\ne1$ for every $a\in\pi_T(C)$ and $\card{\Lambda_C^G(b)}\ne1$ for every $b\in\pi_G(C)$.
\end{enumerate}
The set of couplings is $\cC(T,G)$. For a coupling $C$, the bijection $\pi_T(C)\to\pi_G(C)$ whose graph is $C$ is denoted by $a\mapsto\bar a$. The \emph{transpose} of $C$ is $\{(b,a):(a,b)\in C\}\in\cC(G,T)$.
\end{definition}

By (C2) and (C3), $a\mapsto\bar a$ is an isomorphism between $\pi_T(C)$ and $\pi_G(C)$ with the orders induced by the trees. If $(m,\bar m)$ is the maximal element of $C$, then every other pair of $C$ lies below some maximal element, hence below $(m,\bar m)$; so $a<m$ for every $a\in\pi_T(C)\setminus\{m\}$.

\subsection{Costs and admissible couplings}
\label{subsec:couplings-cost}

The cost of a coupling is the largest of the costs of the vertices of the two trees. A vertex is charged according to the coupled vertices below it.

\begin{definition}[Cost {\cite[Section~4]{pegoraro2025}}]
\label{def:cost}
Let $C\in\cC(T,G)$ and $x\in V_T$.
\begin{enumerate}
\item[\textup{(a)}] If $x\in\pi_T(C)$, then $\cost_C(x)=|f(x)-g(\bar x)|$.
\item[\textup{(b)}] If $x\notin\pi_T(C)$ and $\Lambda_C^T(x)=\emptyset$, let $\varphi_C^T(x)$ be the least vertex $v>x$ with $\Lambda_C^T(v)\ne\emptyset$, if such a vertex exists, and let $h_C^T(x)=\min\{g(\bar a):a\in\pi_T(C),\ a<\varphi_C^T(x)\}$. Then
\begin{equation}
\label{eq:cost-deleted}
 \cost_C(x)=\max\Bigl\{\frac{f(\varphi_C^T(x))-f(x)}{2},\ h_C^T(x)-f(x)\Bigr\}.
\end{equation}
\item[\textup{(c)}] If $x\notin\pi_T(C)$ and $\card{\Lambda_C^T(x)}\ge2$, then $\cost_C(x)=|f(x)-g(\chi)|$, where $\chi=\LCA_G(\{\bar a:a\in\Lambda_C^T(x)\})$.
\item[\textup{(d)}] If $x\notin\pi_T(C)$ and $\card{\Lambda_C^T(x)}=1$, no cost is attached to $x$.
\end{enumerate}
The costs of the vertices of $G$ are defined in the same way with the roles of the two trees exchanged. The coupling $C$ is \emph{admissible} if $\varphi_C^T(x)$ and $\varphi_C^G(y)$ exist for all vertices to which case~\textup{(b)} applies. For an admissible coupling, $\norm{C}$ is the largest cost of a vertex of $T$ or of $G$. A coupling and its transpose have the same cost.
\end{definition}

In~\cite{pegoraro2025} the vertices of cases~(b) and~(c) are called \emph{deleted} and those of case~(d) \emph{unused}. When $g$ is injective, the minimum $h_C^T(x)$ is attained at a single vertex $\eta(x)$ of $G$, and~\eqref{eq:cost-deleted} is the formula of~\cite{pegoraro2025} with $g(\eta(x))$; written with the minimum, it makes sense for arbitrary heights. Definition~9 of~\cite{pegoraro2025} introduces $\norm{C}$ as a supremum over the realizations, and the discussion after it shows that this supremum is the maximum of the costs of the vertices, the unused vertices and the interior points of the edges receiving interpolated values that do not exceed it; the maximum over vertices is taken here as the definition. The minimum that defines $h_C^T(x)$ is over a nonempty set because $\Lambda_C^T(\varphi_C^T(x))\ne\emptyset$. The only point in which Definition~\ref{def:cost} may fail to produce a number is the existence of $\varphi$, and this happens in one configuration only.

\begin{lemma}[Admissible couplings]
\label{lem:admissible}
Let $C\in\cC(T,G)$. There is a vertex $x\in V_T\setminus\pi_T(C)$ with $\Lambda_C^T(x)=\emptyset$ for which $\varphi_C^T(x)$ does not exist if and only if $C=\{(\rho_T,b)\}$ for some $b\in V_G$ and $T$ has more than one vertex. Consequently $C$ is admissible unless it consists of a single pair $(a,b)$ such that $a=\rho_T$ and $\card{V_T}>1$, or $b=\rho_G$ and $\card{V_G}>1$.
\end{lemma}

\begin{proof}
Suppose $C=\{(\rho_T,b)\}$ and $\card{V_T}>1$. No vertex has a coupled vertex strictly below it, so $\Lambda_C^T(v)=\emptyset$ for every $v$; any vertex $x\ne\rho_T$ is then in case~(b) and $\varphi_C^T(x)$ does not exist.

Conversely, let $x\notin\pi_T(C)$ with $\Lambda_C^T(x)=\emptyset$, and assume that $\Lambda_C^T(v)=\emptyset$ for every vertex $v>x$. Let $(m,\bar m)$ be the maximal element of $C$. Then $x\ne m$ because $x$ is not coupled, and $m<x$ is impossible because it would give $\Lambda_C^T(x)\ne\emptyset$. If $x$ and $m$ were incomparable, the vertex $v=x\vee m$ would satisfy $v>x$ and $m<v$, so $\Lambda_C^T(v)\ne\emptyset$. Hence $x<m$. If $m\ne\rho_T$, the vertex $v=\fa_T(m)>x$ has $m$ strictly below it, so $\Lambda_C^T(v)\ne\emptyset$. Hence $m=\rho_T$. If $C$ had a second pair $(a,\bar a)$, then $a<m$ and the vertex $m>x$ would have $\Lambda_C^T(m)\ne\emptyset$. Hence $C=\{(\rho_T,\bar m)\}$, and $\card{V_T}>1$ because $x\ne\rho_T$. The last assertion follows by applying this to $C$ and to its transpose.
\end{proof}

The excluded couplings match a root with a single vertex and nothing else; they are discussed in Section~\ref{subsec:scope-degenerate}, where it is shown that any reasonable completion of the definition assigns them a cost for which the results below remain true.

\subsection{Constrained couplings}
\label{subsec:couplings-constrained}

Constrained couplings are those that preserve the relative position of every coupled vertex with respect to the least common ancestors of pairs of coupled vertices.

\begin{definition}[Constrained coupling {\cite[Definitions~10 and~11]{pegoraro2025}}]
\label{def:constrained}
A coupling $C\in\cC(T,G)$ is \emph{constrained} if, for all $(a,\bar a),(b,\bar b),(c,\bar c)\in C$ with $a,b,c\ne\rho_T$ and $\bar a,\bar b,\bar c\ne\rho_G$,
\begin{equation}
\label{eq:cons}
 c\le\LCA_T(a,b)\quad\Longleftrightarrow\quad\bar c\le\LCA_G(\bar a,\bar b).
\end{equation}
The \emph{constrained interleaving distance} $\dIc(T,G)$ is the least cost of an admissible constrained coupling between $T$ and $G$, and $+\infty$ if there is none.
\end{definition}

A coupling for which~\eqref{eq:cons} holds for all triples of pairs, including those that contain a root, is in particular constrained; this stronger property is the one verified for the canonical coupling in Proposition~\ref{prop:canonical}.

\section{Pruning is truncation of the barcode}
\label{sec:pruning}

This section defines the pruning procedure and proves that it removes exactly the bars shorter than the threshold. The proof follows one removal at a time and shows that the removed leaf is never an eldest leaf, so that the bars of all the other leaves are unchanged.

\subsection{The pruning procedure}
\label{subsec:pruning-def}

The procedure is the one of~\cite[Section~9.1]{pegoraro2025}: remove a leaf with a shortest terminal edge while that edge is shorter than the threshold, suppressing the father whenever it is left with a single child.

\begin{definition}[Pruning]
\label{def:pruning}
Let $(T,f)$ be a finite merge tree. If $T$ has at least two leaves, the \emph{terminal weight} of a leaf $x$ is $w_T(x)=f(\fa_T(x))-f(x)>0$; a leaf is \emph{minimal} if its terminal weight is the least among the leaves of $T$; and $T\setminus x$ denotes the subtree of $T$ spanned by $L(T)\setminus\{x\}$ (Definition~\ref{def:spanned}). Let $\eps>0$. A \emph{run} of the pruning procedure at threshold $\eps$ is a sequence $x_1,\dots,x_N$, $N\ge0$, of leaves of $T$ such that, with $T_0=T$ and $T_i=T_{i-1}\setminus x_i$,
\begin{enumerate}
\item[\textup{(R1)}] for $1\le i\le N$, the tree $T_{i-1}$ has at least two leaves, $x_i$ is a minimal leaf of $T_{i-1}$, and $w_{T_{i-1}}(x_i)<\eps$;
\item[\textup{(R2)}] $T_N$ has a single leaf, or every leaf of $T_N$ has terminal weight at least $\eps$.
\end{enumerate}
The tree $T_N$ is the \emph{outcome} of the run and is denoted by $P_\eps(T)$. The \emph{canonical coupling} is $C_\eps=\{(v,v):v\in V_{P_\eps(T)}\}\subseteq V_T\times V_{P_\eps(T)}$.
\end{definition}

By the transitivity of the spanning construction, $T_i$ is the subtree of $T$ spanned by $L(T)\setminus\{x_1,\dots,x_i\}$, and by Lemma~\ref{lem:spanned}\ref{spanned:removal} the passage from $T_{i-1}$ to $T_i$ deletes $x_i$ and suppresses its father if it is left with one child. A run always exists and has length $N\le\card{L(T)}-1$: one removes minimal leaves as long as (R1) allows. Several runs may exist when different leaves have the same terminal weight. The notation $P_\eps(T)$ is used for the outcome of any run; statements about $P_\eps(T)$ are understood to hold for every run. In~\cite{pegoraro2025} the coupling $C_\eps$ is written as a subset of $V_{P_\eps(T)}\times V_T$; it is the transpose of the one above and has the same cost. That $C_\eps$ is a coupling is proved in Proposition~\ref{prop:canonical}.

\subsection{One step of the procedure}
\label{subsec:pruning-step}

Two facts about a single removal are needed: a minimal leaf always has a leaf at least as old in each sibling branch, and removing a leaf that is not the elder leaf of its father leaves all other bars unchanged.

\begin{lemma}[Older leaves in the sibling branches]
\label{lem:siblings}
Let $(T,f)$ be a finite merge tree with at least two leaves, let $x$ be a minimal leaf and $p=\fa_T(x)$. For every child $c\ne x$ of $p$ there is a leaf $u\le c$ with $f(u)\le f(x)$.
\end{lemma}

\begin{proof}
Let $c\ne x$ be a child of $p$ and let $u$ be any leaf with $u\le c$. Then $u<p$, so $\fa_T(u)\le p$ and
\[
 w_T(u)=f(\fa_T(u))-f(u)\le f(p)-f(u).
\]
If $f(u)>f(x)$, this gives $w_T(u)<f(p)-f(x)=w_T(x)$, contradicting the minimality of $x$. Hence $f(u)\le f(x)$.
\end{proof}

\begin{lemma}[Removing a leaf that is not an elder leaf]
\label{lem:one-step}
Let $(T,f)$ be a finite merge tree with at least two leaves and an elder order $\elder$, let $x$ be a leaf and $p=\fa_T(x)$, and assume that $e(p)\ne x$. Let $T'=T\setminus x$, with the restriction of $\elder$ as elder order, and let $e'$, $\mu'$, $I'_v$ denote the elder leaf, the merge vertices and the bars of $T'$. Then
\begin{enumerate}
\item\label{step:removed} $x\ne v_0$, $\mu(x)=p$, $I_x=[f(x),f(p))$ and $\ell(x)=w_T(x)$;
\item\label{step:elder} $e'(y)=e(y)$ for every $y\in\bT'$;
\item\label{step:bars} $v_0$ is the eldest leaf of $T'$, and $\mu'(v)=\mu(v)$ and $I'_v=I_v$ for every leaf $v\ne v_0$ of $T'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{step:removed} A point $y$ with $x\le y<p$ has base $x$, so $L(y)=\{x\}$ and $e(y)=x$; and $e(p)\ne x$. Hence $E_x=\{y\in\up x:y<p\}$, which is not $\up x$, so $x\ne v_0$ and $\mu(x)=p$ by Lemma~\ref{lem:elder}\ref{elder:segment}.

\ref{step:elder} By Lemma~\ref{lem:spanned}\ref{spanned:removal}, $\bT'$ consists of the points of $\bT$ whose base is not $x$, and the leaves of $T'$ below $y\in\bT'$ are the elements of $L(y)\setminus\{x\}$. If $x\notin L(y)$ there is nothing to prove. If $x\in L(y)$, then $y\in\up x$ and the base of $y$ is not $x$, so $y\ge p$. Since $x\in L(p)$ and $e(p)\ne x$, $e(p)\elder x$; by Lemma~\ref{lem:elder}\ref{elder:monotone}, $e(y)\preceq e(p)\elder x$. Thus $e(y)\ne x$ is the $\elder$-least element of $L(y)\setminus\{x\}$, that is, $e'(y)=e(y)$.

\ref{step:bars} By~\ref{step:removed}, $v_0\ne x$, so $v_0$ is a leaf of $T'$ and it is the $\elder$-least one. Let $v\ne v_0$ be a leaf of $T'$. The set $\up v$ is contained in $\bT'$, and by~\ref{step:elder} the sets $\{y\in\up v:e'(y)=v\}$ and $E_v$ coincide. By Lemma~\ref{lem:elder}\ref{elder:segment}, applied in $T'$ and in $T$, this set is $\{y\in\up v:y<\mu'(v)\}$ and also $\{y\in\up v:y<\mu(v)\}$; by the uniqueness proved there, $\mu'(v)=\mu(v)$ as points of $\bT$. Hence $I'_v=I_v$.
\end{proof}

\subsection{The truncation theorem}
\label{subsec:pruning-truncation}

Lemma~\ref{lem:one-step} applies to every step of a run once the elder order is chosen suitably. With distinct leaf heights there is no choice; in general the order is read off from the run.

\begin{lemma}[Adapted elder order]
\label{lem:adapted}
Let $x_1,\dots,x_N$ be a run of the pruning procedure on $(T,f)$, with trees $T_i$ as in Definition~\ref{def:pruning}, and let $p_i=\fa_{T_{i-1}}(x_i)$. There is an elder order $\elder$ on $T$ such that, for every $i$, the leaf $x_i$ is not the $\elder$-least leaf of $T_{i-1}$ below $p_i$. If the heights of the leaves of $T$ are pairwise distinct, the unique elder order of $T$ has this property.
\end{lemma}

\begin{proof}
Put $\iota(x_i)=i$ for $1\le i\le N$ and $\iota(u)=N+1$ for the leaves $u$ that are not removed, and fix an arbitrary total order $\lhd$ on $L(T)$. For two different leaves $u,v$ let $u\elder v$ if $f(u)<f(v)$, or if $f(u)=f(v)$ and $\iota(u)>\iota(v)$, or if $f(u)=f(v)$, $\iota(u)=\iota(v)$ and $u\lhd v$. This is the lexicographic order of the triples formed by the height, the opposite of $\iota$ and the position for $\lhd$; it is a total order and it refines the heights, so it is an elder order. Among leaves of the same height, those removed later, or never, are older.

Fix $i$. The vertex $p_i$ has a child $c\ne x_i$ in $T_{i-1}$, and Lemma~\ref{lem:siblings}, applied to $T_{i-1}$, gives a leaf $u$ of $T_{i-1}$ with $u\le c$ and $f(u)\le f(x_i)$. Then $u\ne x_i$, $u\le p_i$ and, since $u$ has not been removed in the first $i-1$ steps, $\iota(u)>i=\iota(x_i)$. Whether $f(u)<f(x_i)$ or $f(u)=f(x_i)$, the definition gives $u\elder x_i$. If the heights of the leaves are pairwise distinct, then $f(u)<f(x_i)$ and $u\elder x_i$ for the unique elder order.
\end{proof}

An elder order as in Lemma~\ref{lem:adapted} is said to be \emph{adapted} to the run.

\begin{theorem}[Pruning is truncation]
\label{thm:truncation}
Let $(T,f)$ be a finite merge tree, $\eps>0$, and let $x_1,\dots,x_N$ be a run of the pruning procedure at threshold $\eps$, with outcome $P$, trees $T_i$ and fathers $p_i=\fa_{T_{i-1}}(x_i)$. Let $\elder$ be an elder order adapted to the run. Then:
\begin{enumerate}
\item\label{trunc:weights} $\mu(x_i)=p_i$ and $\ell(x_i)=w_{T_{i-1}}(x_i)$ for every $i$, and $\ell(x_1)\le\ell(x_2)\le\dots\le\ell(x_N)<\eps$.
\item\label{trunc:leaves} $L(P)=R_\eps^\elder$, so $P$ is the subtree of $T$ spanned by $R_\eps^\elder$, and $P$ has $n_\eps(T)$ leaves.
\item\label{trunc:bars} For the restriction of $\elder$ to $L(P)$, the elder leaf of every $y\in\bP$ is $e(y)$, the eldest leaf of $P$ is $v_0$, and the bar of every leaf of $P$ is its bar in $T$. Consequently $\cB_0(P)=\{I\in\cB_0(T):\ell(I)\ge\eps\}$ as multisets, $\cB(P)$ and $\cB(T)$ have the same essential bar, and $r_\eps(T)=\ell(x_N)$ if $N\ge1$, $r_\eps(T)=0$ if $N=0$.
\item\label{trunc:unique} If the heights of the leaves of $T$ are pairwise distinct, $P$ does not depend on the run.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $R_i=L(T)\setminus\{x_1,\dots,x_i\}$, so that $T_i$ is the subtree spanned by $R_i$, and let $e_i$, $\mu_i$ denote the elder leaf and the merge vertices of $T_i$ for the restriction of $\elder$. We prove by induction on $i$ that
\begin{equation}
\label{eq:induction}
 v_0\in R_i,\qquad e_i=e|_{\bT_i},\qquad \mu_i(v)=\mu(v)\ \text{ for all } v\in R_i\setminus\{v_0\}.
\end{equation}
For $i=0$ there is nothing to prove. Let $i\ge1$ and assume~\eqref{eq:induction} for $i-1$. Since $\elder$ is adapted, $x_i$ is not the $\elder$-least leaf of $T_{i-1}$ below $p_i$, that is, $e_{i-1}(p_i)\ne x_i$. Lemma~\ref{lem:one-step}, applied to $T_{i-1}$ and its leaf $x_i$, gives $x_i\ne v_0$, $\mu_{i-1}(x_i)=p_i$, $e_i=e_{i-1}|_{\bT_i}$ and $\mu_i(v)=\mu_{i-1}(v)$ for $v\in R_i\setminus\{v_0\}$. Together with the induction hypothesis this is~\eqref{eq:induction} for $i$, and it also gives $\mu(x_i)=\mu_{i-1}(x_i)=p_i$.

\ref{trunc:weights} We have just seen that $\mu(x_i)=p_i$, so $\ell(x_i)=f(p_i)-f(x_i)=w_{T_{i-1}}(x_i)$, which is smaller than $\eps$ by (R1). Let $2\le i\le N$. The leaf $x_i$ is a leaf of $T_{i-2}$, and its father in $T_{i-1}$ is the least element of $V_{R_{i-1}}$ strictly above it, which is at least its father in $T_{i-2}$ because $V_{R_{i-1}}\subseteq V_{R_{i-2}}$. Hence $w_{T_{i-1}}(x_i)\ge w_{T_{i-2}}(x_i)\ge w_{T_{i-2}}(x_{i-1})$, the last inequality by the minimality of $x_{i-1}$ in $T_{i-2}$. So $\ell(x_i)\ge\ell(x_{i-1})$.

\ref{trunc:leaves} The removed leaves satisfy $x_i\ne v_0$ and $\ell(x_i)<\eps$, so they do not belong to $R_\eps^\elder$. Let $v\in R_N=L(P)$ with $v\ne v_0$. Then $P$ has at least two leaves, so by (R2) the terminal weight of $v$ in $P$ is at least $\eps$. By~\eqref{eq:induction} for $i=N$ and Lemma~\ref{lem:three}\ref{three:terminal} applied in $P$,
\[
 \ell(v)=f(\mu_N(v))-f(v)\ge f(\fa_P(v))-f(v)\ge\eps .
\]
Hence $L(P)=R_\eps^\elder$, and this set has $n_\eps(T)$ elements.

\ref{trunc:bars} The first sentence is~\eqref{eq:induction} for $i=N$. By Proposition~\ref{prop:rank}, $\cB(P)$ can be computed with the restriction of $\elder$, so $\cB_0(P)=\{I_v:v\in L(P)\setminus\{v_0\}\}=\{I_v:v\ne v_0,\ \ell(v)\ge\eps\}$, which is the sub-multiset of $\cB_0(T)=\{I_v:v\ne v_0\}$ formed by the bars of length at least $\eps$; the essential bar of both is $I_{v_0}$. The bars of $T$ of length smaller than $\eps$ are the $I_{x_i}$, and the largest of their lengths is $\ell(x_N)$ by~\ref{trunc:weights}.

\ref{trunc:unique} In that case the elder order is unique and adapted to every run by Lemma~\ref{lem:adapted}, and $P$ is the subtree spanned by $R_\eps^\elder$ by~\ref{trunc:leaves}.
\end{proof}

\begin{corollary}[Concatenation of runs]
\label{cor:concatenation}
Let $0<a\le b$, let $x_1,\dots,x_N$ be a run on $T$ at threshold $a$ with outcome $P_a$, and let $y_1,\dots,y_{N'}$ be a run on $P_a$ at threshold $b$ with outcome $P$. Then $x_1,\dots,x_N,y_1,\dots,y_{N'}$ is a run on $T$ at threshold $b$ with outcome $P$, and $\cB_0(P_a)=\{I\in\cB_0(T):\ell(I)\ge a\}$.
\end{corollary}

\begin{proof}
The trees produced by the concatenated sequence are those of the first run followed by those of the second, by the transitivity of the spanning construction. Condition (R1) holds for the first $N$ steps because $w<a\le b$, and for the last $N'$ steps by assumption; (R2) holds at the end because it holds for the second run. The description of $\cB_0(P_a)$ is Theorem~\ref{thm:truncation}\ref{trunc:bars}.
\end{proof}

\section{Upper bounds: the elder fold}
\label{sec:fold}

The upper bounds of Theorems~\ref{thm:A} and~\ref{thm:C} come from one map, which retracts $\bT$ onto the realization of the pruned tree without changing heights. It is constructed for any set of leaves with the following property, which the sets of retained leaves have.

\subsection{Elder-closed sets of leaves and anchors}
\label{subsec:fold-anchors}

A set of leaves is elder-closed if, whenever it contains a leaf below a point, it contains the elder leaf of that point. Each point outside the spanned subtree then hangs from a well-defined vertex of it.

\begin{definition}[Elder-closed set]
\label{def:elder-closed}
Let $\elder$ be an elder order on $(T,f)$. A nonempty set $R\subseteq L(T)$ is \emph{elder-closed} if $e(x)\in R$ for every $x\in\bT$ with $L(x)\cap R\ne\emptyset$; equivalently, if $e(x)\in R$ for every $x\in\bT_R$. Its \emph{radius} is $r_R=\max(\{\ell(u):u\in L(T)\setminus R\}\cup\{0\})$.
\end{definition}

An elder-closed set contains $v_0=e(\rho_T)$, so the persistences of the leaves outside it are finite. The equivalence in the definition holds because $x\in\bT_R$ means $x\in\up u$ for some $u\in R$, that is, $L(x)\cap R\ne\emptyset$.

\begin{lemma}[Retained leaves are elder-closed]
\label{lem:retained-closed}
Let $\elder$ be an elder order on $(T,f)$ and $\tau>0$. The set $R_\tau^\elder$ is elder-closed and its radius is $r_\tau(T)$.
\end{lemma}

\begin{proof}
Let $x\in\bT$ and $u\in L(x)\cap R_\tau^\elder$, and suppose $u\ne e(x)$. By Lemma~\ref{lem:three}\ref{three:dominance}, $u\ne v_0$ and $\ell(e(x))>\ell(u)\ge\tau$, so $e(x)\in R_\tau^\elder$. The leaves outside $R_\tau^\elder$ are those with $\ell(u)<\tau$, so the radius is the largest length smaller than $\tau$ of a bar of $\cB_0(T)$, or $0$; this is $r_\tau(T)$.
\end{proof}

\begin{lemma}[Anchors]
\label{lem:anchors}
Let $\elder$ be an elder order on $(T,f)$, let $R\subseteq L(T)$ be elder-closed and let $x\in\bT\setminus\bT_R$.
\begin{enumerate}
\item\label{anchor:exists} The set $\up x\cap\bT_R$ has a least element $a(x)$, the \emph{anchor} of $x$. It is a vertex of $T$ and $a(x)>x$. Every point $y$ with $x\le y<a(x)$ is outside $\bT_R$ and has $a(y)=a(x)$.
\item\label{anchor:elder} The leaf $e(a(x))$ belongs to $R$ and $f(e(a(x)))\le f(x)$.
\item\label{anchor:radius} $f(a(x))-f(x)\le r_R$.
\item\label{anchor:leaf} If $x=u$ is a leaf of $T$ not in $R$, then $a(u)\ge\mu(u)$ and $f(a(u))-f(u)\ge\ell(u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{anchor:exists} For $u\in R$ the set $\up x\cap\up u$ is the set of common upper bounds of $x$ and $u$, which is $\up(x\vee u)$. Hence $\up x\cap\bT_R=\bigcup_{u\in R}\up(x\vee u)$. The points $x\vee u$, $u\in R$, lie in the chain $\up x$; let $a(x)$ be the lowest of them. Then $\up x\cap\bT_R=\up a(x)$ and $a(x)$ is its least element. For each $u\in R$ the points $x$ and $u$ are incomparable: $u\le x$ would give $x\in\bT_R$, and $x<u$ is impossible for a leaf $u$. By Lemma~\ref{lem:order}\ref{order:join}, $x\vee u$ is a vertex strictly above $x$. If $x\le y<a(x)$, then $y\in\up x$ and $y\notin\up a(x)=\up x\cap\bT_R$, so $y\notin\bT_R$. Moreover $\up y\subseteq\up x$, so $\up y\cap\bT_R=\up y\cap\up a(x)=\up a(x)$, the last equality because $y<a(x)$; hence $a(y)=a(x)$.

\ref{anchor:elder} Since $a(x)\in\bT_R$, $e(a(x))\in R$ because $R$ is elder-closed. By Lemma~\ref{lem:elder}\ref{elder:height}, $f(e(a(x)))$ is the least height of a point below $a(x)$, and $x$ is such a point.

\ref{anchor:radius} Write $a=a(x)$. Since $a$ is a vertex and $a>x$, the base $\fl{x}$ satisfies $\fl{x}<a$ in $V_T$; let $c$ be the child of $a$ with $\fl{x}\le c$, and let $z=e(c)$. Every point $y$ with $y<a$ and $y\ge z$ lies in the chain $\up z$, which passes through $c$ and then $a$; hence its base is at most $c$, $L(y)\subseteq L(c)$, and $e(y)=z$ because $z$ is the $\elder$-least element of $L(c)$ and belongs to $L(y)$. We claim that $z\notin R$. Let $y_0$ be the larger of the two comparable points $x$ and $c$ (both lie in the chain $\up\fl{x}$). Then $x\le y_0<a$, so $y_0\notin\bT_R$ by~\ref{anchor:exists}, while $y_0\ge c\ge z$; if $z$ were in $R$, then $y_0\in\up z\subseteq\bT_R$. This proves the claim. On the other hand $e(a)\in R$ by~\ref{anchor:elder}, so $e(a)\ne z$. Therefore $E_z=\{y\in\up z:y<a\}$, and $\mu(z)=a$ by Lemma~\ref{lem:elder}\ref{elder:segment}. Thus $\ell(z)=f(a)-f(z)\le r_R$. Finally $L(x)=L(\fl{x})\subseteq L(c)$, so $f(z)\le f(e(x))\le f(x)$ by Lemma~\ref{lem:elder}\ref{elder:height}, and
\[
 f(a)-f(x)\le f(a)-f(z)=\ell(z)\le r_R .
\]

\ref{anchor:leaf} A leaf $u\notin R$ is not in $\bT_R$, because the only leaf below $u$ is $u$. If $y\in E_u$, then $e(y)=u\notin R$, so $y\notin\bT_R$ since $R$ is elder-closed. Hence $a(u)\notin E_u$, that is, $a(u)\ge\mu(u)$, and $f(a(u))-f(u)\ge f(\mu(u))-f(u)=\ell(u)$.
\end{proof}

\subsection{The fold and the interleaving}
\label{subsec:fold-interleaving}

The fold sends a point outside $\bT_R$ to the point of the same height on the path from the elder leaf of its anchor to the anchor.

\begin{proposition}[Elder fold]
\label{prop:fold}
Let $\elder$ be an elder order on $(T,f)$ and let $R\subseteq L(T)$ be elder-closed. Define $\kappa\colon\bT\to\bT_R$ by $\kappa(x)=x$ for $x\in\bT_R$ and
\[
 \kappa(x)=\sigma_T^{\,f(x)-f(e(a(x)))}\bigl(e(a(x))\bigr)\qquad\text{for } x\in\bT\setminus\bT_R .
\]
Then:
\begin{enumerate}
\item\label{fold:height} $\kappa$ is well defined, $f\circ\kappa=f$, $\kappa$ takes values in $\bT_R$ and $\kappa$ is the identity on $\bT_R$;
\item\label{fold:order} $x\le y$ implies $\kappa(x)\le\kappa(y)$, and $d_T(\kappa(x),\kappa(y))\le d_T(x,y)$ for all $x,y\in\bT$;
\item\label{fold:shift} $\sigma_T^t\circ\kappa=\sigma_T^t$ for every $t\ge r_R$; more precisely, $\sigma_T^t(\kappa(x))=\sigma_T^t(x)$ whenever $x\notin\bT_R$ and $t\ge f(a(x))-f(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{fold:height} For $x\notin\bT_R$ the exponent $f(x)-f(e(a(x)))$ is nonnegative by Lemma~\ref{lem:anchors}\ref{anchor:elder}, so $\kappa(x)$ is defined; it lies in $\up e(a(x))\subseteq\bT_R$ because $e(a(x))\in R$, and its height is $f(x)$.

\ref{fold:order} We first note that, for $x\notin\bT_R$,
\begin{equation}
\label{eq:fold-below-anchor}
 \kappa(x)\le a(x).
\end{equation}
Indeed $\kappa(x)$ and $a(x)$ lie in the chain $\up e(a(x))$, and $f(\kappa(x))=f(x)<f(a(x))$. Let $x\le y$. If $x\in\bT_R$, then $y\in\up x\subseteq\bT_R$ and $\kappa(x)=x\le y=\kappa(y)$. If $x\notin\bT_R$ and $y\in\bT_R$, then $y\in\up x\cap\bT_R$, so $a(x)\le y$ and $\kappa(x)\le a(x)\le y=\kappa(y)$ by~\eqref{eq:fold-below-anchor}. If $x\notin\bT_R$ and $y\notin\bT_R$, then $y<a(x)$, because the points of $\up x$ that are not below $a(x)$ are above it and belong to $\bT_R$; hence $a(y)=a(x)$ by Lemma~\ref{lem:anchors}\ref{anchor:exists}, and $\kappa(x)$, $\kappa(y)$ are the points of the chain $\up e(a(x))$ at the heights $f(x)\le f(y)$, so $\kappa(x)\le\kappa(y)$. The inequality for the metric is Lemma~\ref{lem:shift}\ref{shift:lipschitz} with $c=0$.

\ref{fold:shift} Let $x\notin\bT_R$ and $t_0=f(a(x))-f(x)$. The points $x$ and $\kappa(x)$ are both below $a(x)$, by Lemma~\ref{lem:anchors}\ref{anchor:exists} and by~\eqref{eq:fold-below-anchor}, and both have height $f(a(x))-t_0$; by Lemma~\ref{lem:shift}\ref{shift:semigroup}, $\sigma_T^{t_0}(x)=a(x)=\sigma_T^{t_0}(\kappa(x))$. For $t\ge t_0$, applying $\sigma_T^{t-t_0}$ gives $\sigma_T^t(x)=\sigma_T^t(\kappa(x))$. Since $t_0\le r_R$ by Lemma~\ref{lem:anchors}\ref{anchor:radius}, this holds for every $t\ge r_R$; for $x\in\bT_R$ there is nothing to prove.
\end{proof}

\begin{proposition}[Explicit interleaving]
\label{prop:fold-interleaving}
Let $\elder$ be an elder order on $(T,f)$, let $R\subseteq L(T)$ be elder-closed with radius $r=r_R$, and let $\kappa$ be the fold of Proposition~\ref{prop:fold}. The maps
\[
 \alpha=\sigma_T^{r/2}\circ\kappa\colon\bT\to\bT_R,\qquad\beta=\sigma_T^{r/2}|_{\bT_R}\colon\bT_R\to\bT
\]
form an $r/2$-interleaving between $T$ and the subtree $T_R$ spanned by $R$. Consequently $\dI(T,T_R)\le r_R/2$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:spanned}\ref{spanned:real}, $\bT_R$ is the realization of $T_R$, it is closed under the shifts of $\bT$, and its own shifts and metric are the restrictions of those of $\bT$. The maps $\alpha$ and $\beta$ are $1$-Lipschitz by Lemma~\ref{lem:shift}\ref{shift:lipschitz} and Proposition~\ref{prop:fold}\ref{fold:order}, hence continuous, and they raise heights by $r/2$ by Proposition~\ref{prop:fold}\ref{fold:height}. For $x\in\bT$,
\[
 \beta\alpha(x)=\sigma_T^{r/2}\sigma_T^{r/2}\kappa(x)=\sigma_T^{r}(\kappa(x))=\sigma_T^{r}(x)
\]
by Proposition~\ref{prop:fold}\ref{fold:shift}. For $y\in\bT_R$, the point $\sigma_T^{r/2}(y)$ is in $\bT_R$, where $\kappa$ is the identity, so $\alpha\beta(y)=\sigma_T^{r/2}\sigma_T^{r/2}(y)=\sigma_T^{r}(y)$, which is the shift by $r$ of $\bT_R$.
\end{proof}

\subsection{The canonical coupling}
\label{subsec:fold-canonical}

The same anchors compute the cost of the coupling that matches every vertex of a spanned subtree with itself.

\begin{proposition}[Canonical coupling]
\label{prop:canonical}
Let $\elder$ be an elder order on $(T,f)$, let $R\subseteq L(T)$ be elder-closed and let $C_R=\{(v,v):v\in V_R\}\subseteq V_T\times V_{T_R}$. Then:
\begin{enumerate}
\item\label{canon:coupling} $C_R$ is an admissible coupling between $T$ and $T_R$, and~\eqref{eq:cons} holds for all triples of pairs of $C_R$; in particular $C_R$ is constrained.
\item\label{canon:cost} The vertices of $T$ in $\bT_R\setminus V_R$ are unused, the vertices $x$ of $T$ outside $\bT_R$ have $\varphi_{C_R}^T(x)=a(x)$ and $\cost_{C_R}(x)=(f(a(x))-f(x))/2$, and $\norm{C_R}=r_R/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $P=T_R$ and $C=C_R$. By Lemma~\ref{lem:spanned}\ref{spanned:tree}, $P$ is a finite merge tree whose order is the restriction of that of $V_T$.

\ref{canon:coupling} (C2) and (C3) are clear, and (C1) holds because the pair formed by the greatest element of $V_R$ is above all the others. For $v\in V_R$, an element $b\in V_R$ is maximal in $\{b'\in V_R:b'<v\}$ if and only if the least element of $V_R$ strictly above $b$ is $v$, that is, if and only if $b$ is a child of $v$ in $P$; so $\Lambda_C^T(v)$ and $\Lambda_C^P(v)$ are both the set of children of $v$ in $P$, which is empty or has at least two elements. This is (C4). If $C$ is a single pair $(v,v)$, then $V_R=\{v\}$, so $P$ has one vertex, and $v$ is a leaf of $T$, which is the root of $T$ only if $T$ has one vertex; by Lemma~\ref{lem:admissible}, $C$ is admissible. Finally $\LCA_T(v,v')=\LCA_P(v,v')$ for $v,v'\in V_R$ by Lemma~\ref{lem:spanned}\ref{spanned:tree}, and the order of $P$ is the restriction of that of $T$, so both sides of~\eqref{eq:cons} are the same statement for every triple.

\ref{canon:cost} All vertices of $P$ are coupled with cost $|f(v)-f(v)|=0$, and so are the vertices of $T$ in $V_R$. Let $x\in V_T\setminus V_R$.

Suppose $x\in\bT_R$. By Lemma~\ref{lem:spanned}\ref{spanned:closed}, $V_R\cap\dn x$ has a greatest element $m$, and $m\ne x$. Every element of $V_R$ strictly below $x$ is at most $m$, so $\Lambda_C^T(x)=\{m\}$ and $x$ is unused.

Suppose $x\notin\bT_R$. An element of $V_R$ below $x$ would have a leaf of $R$ below it, which would put $x$ in $\bT_R$; so $\Lambda_C^T(x)=\emptyset$ and case~(b) of Definition~\ref{def:cost} applies. For a vertex $v>x$, the set $\Lambda_C^T(v)$ is nonempty if and only if some element of $V_R$ is strictly below $v$, if and only if some leaf of $R$ is strictly below $v$, if and only if $v\in\bT_R$ (a vertex $v>x$ is not a leaf). Hence $\varphi_C^T(x)$ is the lowest vertex of $T$ in $\up x\cap\bT_R$, which is the anchor $a(x)$ by Lemma~\ref{lem:anchors}\ref{anchor:exists}. Next, $h_C^T(x)$ is the least height of an element of $V_R$ strictly below $a(x)$. Every such element has a leaf of $R$ below it, of smaller or equal height; and $e(a(x))$ is a leaf of $R$ strictly below $a(x)$ whose height is the least height of a point below $a(x)$, by Lemmas~\ref{lem:anchors}\ref{anchor:elder} and~\ref{lem:elder}\ref{elder:height}. So $h_C^T(x)=f(e(a(x)))\le f(x)$, the second term of~\eqref{eq:cost-deleted} is at most $0$, the first one is positive, and
\[
 \cost_C(x)=\frac{f(a(x))-f(x)}{2}\le\frac{r_R}{2}
\]
by Lemma~\ref{lem:anchors}\ref{anchor:radius}. This proves $\norm{C}\le r_R/2$. If $r_R=0$ the proof is complete. Otherwise let $u\notin R$ be a leaf with $\ell(u)=r_R$. It is a vertex of $T$ outside $\bT_R$, and by Lemma~\ref{lem:anchors}\ref{anchor:leaf}, $\cost_C(u)=(f(a(u))-f(u))/2\ge\ell(u)/2=r_R/2$.
\end{proof}

\section{Lower bounds: capacity}
\label{sec:capacity}

The lower bounds rest on one geometric fact: leaves with long bars stay apart for a long time. It is turned into three counting statements of the same form, for couplings, for interleavings and for matchings of barcodes. In each of them a tree $G$ that is close to $T$ must have at least $n_\tau(T)$ leaves, where $n_\tau(T)$ is one plus the number of bars of $T$ of length at least $\tau$.

\subsection{Separation of leaves with long bars}
\label{subsec:capacity-separation}

The sets $R_\tau^\elder$ of Definition~\ref{def:retained} are separated in the following sense.

\begin{lemma}[Separation]
\label{lem:separation}
Let $\elder$ be an elder order on $(T,f)$, let $\tau>0$ and let $u\ne v$ be two elements of $R_\tau^\elder$. If $x,y\in\bT$ satisfy $x\ge u$, $y\ge v$, $f(x)-f(u)<\tau$ and $f(y)-f(v)<\tau$, then $x$ and $y$ are incomparable.
\end{lemma}

\begin{proof}
The statement is symmetric in $(u,x)$ and $(v,y)$, so we may assume $u\elder v$. Then $v\ne v_0$, hence $\ell(v)\ge\tau$, and Lemma~\ref{lem:three}\ref{three:separation} gives
\[
 f(u\vee v)\ge\max\{f(u),f(v)\}+\tau .
\]
If $x\le y$, then $y$ is above $u$ and $v$, so $y\ge u\vee v$ and $f(y)\ge f(v)+\tau$, contrary to the hypothesis. If $y\le x$, then $x\ge u\vee v$ and $f(x)\ge f(u)+\tau$, again a contradiction.
\end{proof}

\subsection{Capacity for couplings}
\label{subsec:capacity-couplings}

For couplings only the axioms (C2) and (C3) and the deletion cost of the leaves are needed. The statement is therefore formulated for sets of pairs satisfying a weak covering condition, which every admissible coupling satisfies.

\begin{proposition}[Capacity for couplings]
\label{prop:capacity-couplings}
Let $(T,f)$ and $(G,g)$ be finite merge trees, let $C\subseteq V_T\times V_G$ be a nonempty set satisfying \textup{(C2)} and \textup{(C3)}, and let $\delta\ge0$. Assume that
\begin{itemize}
\item[$(\star)$] for every leaf $z\in L(T)\setminus\pi_T(C)$ there are a vertex $a_z>z$ with $f(a_z)-f(z)\le2\delta$ and an element of $\pi_T(C)$ below or equal to $a_z$.
\end{itemize}
Then, for every $\tau>2\delta$,
\begin{equation}
\label{eq:capacity}
 n_\tau(T)\le\card{\min\pi_T(C)}=\card{\min\pi_G(C)}\le\card{L(G)},
\end{equation}
where $\min$ denotes the set of minimal elements for the order of the tree. Every admissible coupling $C$ satisfies $(\star)$ with $\delta=\norm{C}$.
\end{proposition}

\begin{proof}
Fix an elder order $\elder$ on $T$ and let $R=R_\tau^\elder$, a set with $n_\tau(T)$ elements. For $z\in R$ define a vertex $a_z\ge z$ and a minimal element $m_z$ of $\pi_T(C)$ as follows. If $z\in\pi_T(C)$, put $a_z=m_z=z$; a leaf is minimal in any subset of $V_T$ containing it. If $z\notin\pi_T(C)$, let $a_z$ be given by $(\star)$ and let $m_z$ be a minimal element of $\pi_T(C)$ below or equal to the element of $\pi_T(C)$ provided by $(\star)$. In both cases
\[
 z\le a_z,\qquad f(a_z)-f(z)\le2\delta<\tau,\qquad m_z\le a_z .
\]
Let $z\ne z'$ in $R$ and suppose $m_z=m_{z'}=m$. Then $a_z$ and $a_{z'}$ both lie in the chain $\up m$, so they are comparable, which contradicts Lemma~\ref{lem:separation}. Hence $z\mapsto m_z$ is injective and $n_\tau(T)\le\card{\min\pi_T(C)}$.

By (C2) the set $C$ is the graph of a bijection $a\mapsto\bar a$ from $\pi_T(C)$ onto $\pi_G(C)$, and by (C3) this bijection and its inverse preserve the strict orders; so it maps the minimal elements of $\pi_T(C)$ onto those of $\pi_G(C)$. The minimal elements of $\pi_G(C)$ are pairwise incomparable vertices of $G$. Choose a leaf of $G$ below each of them; by Lemma~\ref{lem:order}\ref{order:leaves} these leaves are pairwise different. Hence $\card{\min\pi_G(C)}\le\card{L(G)}$.

Finally let $C$ be an admissible coupling and $z\in L(T)\setminus\pi_T(C)$. No vertex is strictly below a leaf, so $\Lambda_C^T(z)=\emptyset$ and case~(b) of Definition~\ref{def:cost} applies: the vertex $a_z=\varphi_C^T(z)>z$ exists, some element of $\pi_T(C)$ is strictly below it, and $f(a_z)-f(z)\le2\cost_C(z)\le2\norm{C}$ by~\eqref{eq:cost-deleted}.
\end{proof}

Proposition~\ref{prop:capacity-couplings} does not require the minimal elements of $\pi_T(C)$ to be leaves, and it does not use (C1), (C4) or the costs of the vertices of $G$. It applies in particular to constrained couplings.

\subsection{Capacity for interleavings and for barcodes}
\label{subsec:capacity-interleavings}

The same count works for continuous maps, without passing through couplings or through any stability theorem.

\begin{proposition}[Capacity for interleavings]
\label{prop:capacity-interleavings}
Let $(T,f)$ and $(G,g)$ be finite merge trees and suppose that there is a $\delta$-interleaving $(\alpha,\beta)$ between them. Then $n_\tau(T)\le\card{L(G)}$ for every $\tau>2\delta$.
\end{proposition}

\begin{proof}
Fix an elder order $\elder$ on $T$ and let $R=R_\tau^\elder$. Let $u\ne v$ in $R$. By Lemma~\ref{lem:separation}, applied to $x=\sigma_T^{2\delta}(u)$ and $y=\sigma_T^{2\delta}(v)$, these two points are incomparable. The map $\beta$ is order preserving by Corollary~\ref{cor:height-shifting}. If $\alpha(u)\le\alpha(v)$, then $\sigma_T^{2\delta}(u)=\beta\alpha(u)\le\beta\alpha(v)=\sigma_T^{2\delta}(v)$, which is false; likewise $\alpha(v)\le\alpha(u)$ is impossible. Hence the points $\alpha(u)$, $u\in R$, are pairwise incomparable points of $\bG$; in particular they are pairwise different. By Lemma~\ref{lem:order}\ref{order:leaves} the sets $L(\alpha(u))$, $u\in R$, are nonempty and pairwise disjoint subsets of $L(G)$. Therefore $n_\tau(T)=\card{R}\le\card{L(G)}$.
\end{proof}

The proof uses only that $\beta$ is order preserving and that $\beta\alpha=\sigma_T^{2\delta}$; neither the continuity of $\alpha$ nor the identity $\alpha\beta=\sigma_G^{2\delta}$ plays a role.

\begin{proposition}[Capacity for barcodes]
\label{prop:capacity-barcodes}
Let $(T,f)$ and $(G,g)$ be finite merge trees and $\tau>0$. If $\dB(\cB(T),\cB(G))<\tau/2$, then $n_\tau(T)\le\card{L(G)}$.
\end{proposition}

\begin{proof}
Let $M$ be a matching between $\cB(T)$ and $\cB(G)$ of cost smaller than $\tau/2$. A bar of $\cB_0(T)$ of length at least $\tau$ is matched, because leaving it unmatched costs at least $\tau/2$; and it is matched to a bar of $\cB_0(G)$, because matching a bounded interval with the essential bar of $G$ costs $+\infty$. Since $M$ is injective, $n_\tau(T)-1\le\card{\cB_0(G)}=\card{L(G)}-1$.
\end{proof}

\section{Proofs of the main results}
\label{sec:proofs}

The four statements of Section~\ref{subsec:intro-results} are now assembled from Sections~\ref{sec:pruning}--\ref{sec:capacity}.

\subsection{Proof of Theorem~\ref{thm:A}}
\label{subsec:proof-A}

Fix a run of the pruning procedure at threshold $\eps$ with outcome $P$ and an elder order $\elder$ adapted to it (Lemma~\ref{lem:adapted}), and put $R=R_\eps^\elder$ and $r=r_\eps(T)$. By Theorem~\ref{thm:truncation}\ref{trunc:leaves}, $P$ is the subtree $T_R$ spanned by $R$, so $C_\eps$ is the coupling $C_R$ of Proposition~\ref{prop:canonical}; by Lemma~\ref{lem:retained-closed}, $R$ is elder-closed with radius $r$.

\emph{Barcodes.} The description of $\cB_0(P)$ and the equality of the essential bars are Theorem~\ref{thm:truncation}\ref{trunc:bars}, and the independence of $P$ from the run for distinct leaf heights is Theorem~\ref{thm:truncation}\ref{trunc:unique}.

\emph{Upper bounds.} By Proposition~\ref{prop:canonical}, $C_\eps$ is admissible and constrained and $\norm{C_\eps}=r/2$; hence the minimum of $\norm{C}$ over the admissible couplings between $T$ and $P$ and $\dIc(T,P)$ are at most $r/2$. By Proposition~\ref{prop:fold-interleaving}, there is an explicit $r/2$-interleaving between $T$ and $P$, so $\dI(T,P)\le r/2$. For the barcodes, match the bar of each leaf $v\in L(P)$ in $\cB(T)$ with its bar in $\cB(P)$; the two intervals are equal by Theorem~\ref{thm:truncation}\ref{trunc:bars}, so the matched pairs cost $0$. The unmatched bars are those of the removed leaves, and each of them costs half its length, at most $r/2$. Hence $\dB(\cB(T),\cB(P))\le r/2$.

\emph{Lower bounds.} If $r=0$ there is nothing to prove. Let $r>0$. Every bar of length at least $\eps$ has length at least $r$, and some bar has length exactly $r<\eps$; hence, by Theorem~\ref{thm:truncation}\ref{trunc:leaves},
\begin{equation}
\label{eq:one-more}
 n_r(T)\ge n_\eps(T)+1=\card{L(P)}+1 .
\end{equation}
If an admissible coupling between $T$ and $P$ had cost smaller than $r/2$, Proposition~\ref{prop:capacity-couplings} with $\tau=r$ would give $n_r(T)\le\card{L(P)}$, contradicting~\eqref{eq:one-more}. Thus every admissible coupling has cost at least $r/2$; in particular $\dIc(T,P)\ge r/2$. In the same way Proposition~\ref{prop:capacity-interleavings} shows that every $\delta$-interleaving between $T$ and $P$ has $\delta\ge r/2$, so $\dI(T,P)\ge r/2$, and Proposition~\ref{prop:capacity-barcodes} gives $\dB(\cB(T),\cB(P))\ge r/2$.

The two sets of inequalities give~\eqref{eq:thmA}; the minimum over admissible couplings is attained by $C_\eps$ and $\dI(T,P)$ by the interleaving of Proposition~\ref{prop:fold-interleaving}. \qed

\subsection{Proof of Theorem~\ref{thm:B}}
\label{subsec:proof-B}

\ref{thmB:capacity} If $\dI(T,G)<\tau/2$, there is a $\delta$-interleaving with $\delta<\tau/2$ and Proposition~\ref{prop:capacity-interleavings} applies. The other two cases are Propositions~\ref{prop:capacity-barcodes} and~\ref{prop:capacity-couplings}.

\ref{thmB:budget} Let $1\le k<n$ and let $G$ have at most $k$ leaves. The bars of lengths $\lambda_1,\dots,\lambda_k$ have length at least $\lambda_k$, so $n_{\lambda_k}(T)\ge k+1>\card{L(G)}$. By~\ref{thmB:capacity} with $\tau=\lambda_k$, $\dI(T,G)\ge\lambda_k/2$ and every admissible coupling between $T$ and $G$ has cost at least $\lambda_k/2$; in particular $\dIc(T,G)\ge\lambda_k/2$. For the converse let $\eps$ be the least of the numbers $\lambda_i$ that are larger than $\lambda_k$, or $\eps=\lambda_k+1$ if there is none. Then $\eps>\lambda_k$, the bars of length at least $\eps$ are those of length larger than $\lambda_k$, of which there are at most $k-1$, and the largest bar length smaller than $\eps$ is $\lambda_k$. Hence $P=P_\eps(T)$ has $n_\eps(T)\le k$ leaves and $r_\eps(T)=\lambda_k$, and Theorem~\ref{thm:A} gives $\dI(T,P)=\dIc(T,P)=\norm{C_\eps}=\lambda_k/2$.

\ref{thmB:tolerance} Let $\delta\ge0$ and $m=\card{\{i:\lambda_i>2\delta\}}$, so that $\lambda_1,\dots,\lambda_m$ are the lengths larger than $2\delta$. Let $G$ satisfy $\dI(T,G)\le\delta$. If $m=0$, then $\card{L(G)}\ge1=1+m$. If $m\ge1$, then $\dI(T,G)\le\delta<\lambda_m/2$, and~\ref{thmB:capacity} with $\tau=\lambda_m$ gives $\card{L(G)}\ge n_{\lambda_m}(T)\ge1+m$. For the converse, if $m=n-1$ the tree $T$ itself has $n=1+m$ leaves and $\dI(T,T)=0$. If $m<n-1$, let $\eps=\lambda_m$ if $m\ge1$ and $\eps=2\delta+1$ if $m=0$. Then $\eps>2\delta$, the bars of length at least $\eps$ are the $m$ bars of length larger than $2\delta$, and the largest bar length smaller than $\eps$ is at most $2\delta$. So $P_\eps(T)$ has $n_\eps(T)=1+m$ leaves, and $\dI(T,P_\eps(T))=r_\eps(T)/2\le\delta$ by Theorem~\ref{thm:A}. \qed

\subsection{Proof of Theorem~\ref{thm:C}}
\label{subsec:proof-C}

Fix runs on $T$ at threshold $\eps$ and on $G$ at threshold $\eps'$, with outcomes $P$ and $P'$, and elder orders adapted to them. As in Section~\ref{subsec:proof-A}, $P=T_R$ and $P'=G_{R'}$ for elder-closed sets $R\subseteq L(T)$ and $R'\subseteq L(G)$ of radii $r=r_\eps(T)$ and $r'=r_{\eps'}(G)$, with realizations $\bT_R\subseteq\bT$ and $\bG_{R'}\subseteq\bG$. Let $\kappa\colon\bT\to\bT_R$ and $\kappa'\colon\bG\to\bG_{R'}$ be the folds of Proposition~\ref{prop:fold}.

Let $(\alpha_0,\beta_0)$ be a $\delta$-interleaving between $P$ and $P'$, put $\delta'=\max\{\delta,r/2,r'/2\}$ and $s=\delta'-\delta\ge0$, and define
\[
 \alpha=\sigma_G^{s}\circ\alpha_0\circ\kappa\colon\bT\to\bG,\qquad
 \beta=\sigma_T^{s}\circ\beta_0\circ\kappa'\colon\bG\to\bT .
\]
These maps are continuous, as compositions of continuous maps (Proposition~\ref{prop:fold}\ref{fold:order} and Lemma~\ref{lem:shift}\ref{shift:lipschitz}), and they raise heights by $\delta+s=\delta'$ because the folds preserve heights. Let $x\in\bT$. The point $\sigma_G^{s}\alpha_0\kappa(x)$ lies in $\bG_{R'}$, where $\kappa'$ is the identity, so
\[
 \beta\alpha(x)=\sigma_T^{s}\beta_0\,\sigma_G^{s}\alpha_0\kappa(x)
 =\sigma_T^{2s}\beta_0\alpha_0\kappa(x)
 =\sigma_T^{2s}\sigma_T^{2\delta}\kappa(x)
 =\sigma_T^{2\delta'}(\kappa(x))
 =\sigma_T^{2\delta'}(x).
\]
The second equality is Corollary~\ref{cor:height-shifting} applied to $\beta_0$, whose source and target carry the restrictions of the shifts of $\bG$ and $\bT$ (Lemma~\ref{lem:spanned}\ref{spanned:real}); the third is (I2) for $(\alpha_0,\beta_0)$; the last is Proposition~\ref{prop:fold}\ref{fold:shift}, since $2\delta'\ge r$. Symmetrically $\alpha\beta=\sigma_G^{2\delta'}$, since $2\delta'\ge r'$. Thus $(\alpha,\beta)$ is a $\delta'$-interleaving between $T$ and $G$ and $\dI(T,G)\le\max\{\delta,r/2,r'/2\}$. Taking the infimum over the numbers $\delta$ for which $P$ and $P'$ are $\delta$-interleaved gives~\eqref{eq:thmC}.

For~\eqref{eq:thmC-two-sided}, the right-hand side of~\eqref{eq:thmC} is at most $\dI(P,P')+(r+r')/2$. In the other direction, $\dI$ is symmetric by definition, and Lemma~\ref{lem:triangle} and Theorem~\ref{thm:A} give
\[
 \dI(P,P')\le\dI(P,T)+\dI(T,G)+\dI(G,P')=\frac r2+\dI(T,G)+\frac{r'}2 .
\]
Finally let $G=P_\eps(T)$ and $\eps'\le\eps$. By (R2), $G$ has a single leaf or all its terminal weights are at least $\eps\ge\eps'$, so the only run on $G$ at threshold $\eps'$ is the empty one: $P_{\eps'}(G)=G$ and $r_{\eps'}(G)=0$. The right-hand side of~\eqref{eq:thmC} is then $\max\{0,r/2,0\}=r/2=\dI(T,G)$ by Theorem~\ref{thm:A}. \qed

\subsection{Proof of Corollary~\ref{cor:D}}
\label{subsec:proof-D}

Let $0<a\le b$ and let $P_a=P_a(T)$ be the outcome of a run at threshold $a$. By Corollary~\ref{cor:concatenation}, the outcome $P_b(P_a)$ of any run on $P_a$ at threshold $b$ is the outcome of a run on $T$ at threshold $b$, and $\cB_0(P_a)=\{I\in\cB_0(T):\ell(I)\ge a\}$. Theorem~\ref{thm:A}, applied to the tree $P_a$ and the threshold $b$, gives
\[
 \dI\bigl(P_a,P_b(P_a)\bigr)=\frac{r_b(P_a)}{2}=\frac12\max\bigl(\{\ell(I):I\in\cB_0(T),\ a\le\ell(I)<b\}\cup\{0\}\bigr),
\]
which is~\eqref{eq:corD}. Let now $0<a\le b\le c$ and $T_a=P_a(T)$, $T_b=P_b(T_a)$, $T_c=P_c(T_b)$. By Theorem~\ref{thm:truncation}\ref{trunc:bars}, applied twice, $\cB_0(T_b)=\{I\in\cB_0(T):\ell(I)\ge b\}$. By Corollary~\ref{cor:concatenation}, applied to $T_a$ and the thresholds $b\le c$, $T_c$ is an outcome of pruning $T_a$ at threshold $c$. Hence, by~\eqref{eq:corD} and Theorem~\ref{thm:A},
\[
 \dI(T_a,T_b)=\tfrac12\,\ell^{*}_{[a,b)},\qquad \dI(T_b,T_c)=\tfrac12\,\ell^{*}_{[b,c)},\qquad \dI(T_a,T_c)=\tfrac12\,\ell^{*}_{[a,c)},
\]
where $\ell^{*}_J$ is the largest length in $J$ of a bar of $\cB_0(T)$, or $0$ if there is none. Since $\ell^{*}_{[a,c)}=\max\{\ell^{*}_{[a,b)},\ell^{*}_{[b,c)}\}$, the last identity of Corollary~\ref{cor:D} follows. \qed

\section{Scope of the hypotheses}
\label{sec:scope}

Theorems~\ref{thm:A}--\ref{thm:C} are stated for finite merge trees without one-child vertices, for admissible couplings and for the strict removal rule. This section shows that the first restriction is necessary and that the other conventions do not affect the results.

\subsection{Vertices with exactly one child}
\label{subsec:scope-unary}

Condition~(ii) of Definition~\ref{def:merge-tree} is not part of Definition~3 of~\cite{pegoraro2025}, which only asks that the root have at least two children. The following example shows that the bound~\eqref{eq:intro-pegoraro-bound}, and with it the statement of the conjecture, requires it.

\begin{example}[A chain of one-child vertices]
\label{ex:unary}
Let $U$ be the rooted tree with a root $q_{10}$ of height $10$ whose children are a leaf $u$ of height $-5$ and a vertex $q_9$, and with a chain $q_9>q_8>\dots>q_0$ in which $q_{i-1}$ is the only child of $q_i$ and $f(q_i)=i$; the vertex $q_0$ is a leaf. Heights are injective and increase towards the root, and the root has two children, but $q_1,\dots,q_9$ have one child each. Apply the removal rule literally at threshold $\eps=3/2$. The leaves are $u$, with terminal edge of length $15$, and $q_0$, with terminal edge of length $1$; so $q_0$ is removed. Its father $q_1$ is left without children: it is now a leaf with terminal edge of length $1$, and it is removed next. After ten steps the whole chain has disappeared, the root is left with the single child $u$ and is suppressed, and the outcome is the one-vertex tree $\{u\}$. The set $C=\{(u,u)\}$ satisfies (C1)--(C4). For the vertex $q_0$ of $U$, $\Lambda_C^U(q_0)=\emptyset$, the least vertex above $q_0$ with a coupled vertex strictly below it is the root, and the only coupled vertex has height $-5$; by~\eqref{eq:cost-deleted},
\[
 \cost_C(q_0)=\max\Bigl\{\frac{10-0}{2},\,-5-0\Bigr\}=5>\frac34=\frac\eps2 .
\]
No convention on costs repairs this. Suppressing the vertices $q_1,\dots,q_9$ gives the finite merge tree $U^\circ$ with a root of height $10$ and two leaves of heights $-5$ and $0$, which has the same realization as $U$ (the formula of Definition~\ref{def:realization} yields isomorphic ordered sets with heights) and whose only finite bar is $[0,10)$. The realization of the outcome is the ray $[-5,+\infty)$, and it is the outcome of pruning $U^\circ$ at any threshold larger than $10$; by Theorem~\ref{thm:A}, its interleaving distance to $U^\circ$ is $5$. In $U^\circ$ the terminal edge of the leaf of height $0$ has length $10$, and pruning at threshold $3/2$ removes nothing.
\end{example}

For a tree with one-child vertices the terminal edge of a leaf is not the branch that separates it from the rest of the tree, and the removal rule erases a long branch piece by piece. Such vertices must be suppressed before pruning; this does not change the realization and produces a finite merge tree in the sense of Definition~\ref{def:merge-tree}.

\subsection{The root and outcomes with one leaf}
\label{subsec:scope-root}

Two conventions concerning the root are built into Definition~\ref{def:pruning}. First, when the root is left with a single child it is suppressed and the child becomes the root, as in the figure that illustrates pruning in~\cite[Section~9.1]{pegoraro2025}, where the root of the pruned tree is not the root of the original one. This is forced by the axioms: if the root $\rho$ were kept with a single child $c$, then $\Lambda(\rho)=\{c\}$ and the pair $(\rho,\rho)$ would violate (C4). Second, when all leaves but one are removed the outcome is the one-vertex tree, whose realization is a ray. This tree is not a merge tree in the sense of~\cite{pegoraro2025}, but couplings with it and their costs are defined by the same formulas, and Theorem~\ref{thm:A} covers it: $\cB_0(P)$ is then empty and $r_\eps(T)=\lambda_1$ is the largest finite bar length of $T$.

\subsection{Couplings without a defined cost}
\label{subsec:scope-degenerate}

By Lemma~\ref{lem:admissible}, the couplings excluded from the minimum in Theorem~\ref{thm:A} are those formed by a single pair that contains the root of a tree with more than one vertex. In~\cite[Section~3]{pegoraro2025} the vertex $\varphi(x)$ is described in words as the first vertex above $x$ whose subtree contains a vertex that is not deleted, and the subtree of a vertex contains the vertex itself. Read in this way, the definition has no gap, and the results are unchanged.

\begin{proposition}[The subtree reading]
\label{prop:weak-reading}
For $C\in\cC(T,G)$ and $x\in V_T\setminus\pi_T(C)$ with $\Lambda_C^T(x)=\emptyset$, let $\tilde\varphi_C^T(x)$ be the least vertex $v>x$ such that some element of $\pi_T(C)$ is below or equal to $v$, and $\tilde h_C^T(x)=\min\{g(\bar a):a\in\pi_T(C),\ a\le\tilde\varphi_C^T(x)\}$. Let $\widetilde{\cost}_C$ and $\lVert C\rVert_\infty^{\sim}$ be defined as in Definition~\ref{def:cost} with $\tilde\varphi$ and $\tilde h$ in place of $\varphi$ and $h$, in both trees. Then:
\begin{enumerate}
\item\label{weak:exists} $\tilde\varphi_C^T(x)$ always exists, and $\tilde\varphi_C^T(x)\le\varphi_C^T(x)$ whenever the latter exists;
\item\label{weak:star} every coupling $C$ satisfies condition $(\star)$ of Proposition~\ref{prop:capacity-couplings} with $\delta=\lVert C\rVert_\infty^{\sim}$;
\item\label{weak:canonical} for an elder-closed set $R\subseteq L(T)$, $\lVert C_R\rVert_\infty^{\sim}=r_R/2$.
\end{enumerate}
Consequently Theorem~\ref{thm:A} and Theorem~\ref{thm:B}\ref{thmB:capacity}--\ref{thmB:budget} hold with $\lVert\cdot\rVert_\infty^{\sim}$ in place of $\norm{\cdot}$ and with the minimum taken over all couplings.
\end{proposition}

\begin{proof}
\ref{weak:exists} Let $(m,\bar m)$ be the maximal element of $C$. As in the proof of Lemma~\ref{lem:admissible}, $x\ne m$ and $m<x$ is impossible. If $x<m$, the vertex $v=m$ is above $x$ and has the element $m$ of $\pi_T(C)$ below or equal to it; if $x$ and $m$ are incomparable, $v=x\vee m$ has this property. So the set of such vertices is a nonempty subset of the chain of vertices above $x$ and has a least element. If $\varphi_C^T(x)$ exists, it has an element of $\pi_T(C)$ strictly below it, so it belongs to that set.

\ref{weak:star} Let $z\in L(T)\setminus\pi_T(C)$. Then $\Lambda_C^T(z)=\emptyset$, the vertex $a_z=\tilde\varphi_C^T(z)>z$ has an element of $\pi_T(C)$ below or equal to it, and $f(a_z)-f(z)\le2\,\widetilde{\cost}_C(z)\le2\lVert C\rVert_\infty^{\sim}$.

\ref{weak:canonical} Only case~(b) of Definition~\ref{def:cost} is affected, and for $C_R$ it concerns the vertices $x$ of $T$ outside $\bT_R$. For a vertex $v>x$, some element of $V_R$ is below or equal to $v$ if and only if some leaf of $R$ is below $v$, if and only if $v\in\bT_R$. Hence $\tilde\varphi_{C_R}^T(x)=a(x)=\varphi_{C_R}^T(x)$. The least height of an element of $V_R$ below or equal to $a(x)$ is again $f(e(a(x)))$, so $\tilde h=h$. All costs agree with those of Proposition~\ref{prop:canonical}.

For the last assertion, the upper bounds in the proofs of Theorems~\ref{thm:A} and~\ref{thm:B}\ref{thmB:budget} come from $C_\eps$, whose cost is unchanged by~\ref{weak:canonical}, and the lower bounds come from Proposition~\ref{prop:capacity-couplings}, which applies to every coupling by~\ref{weak:star}.
\end{proof}

For a coupling $\{(\rho_T,b)\}$ the subtree reading gives $\tilde\varphi(x)=\rho_T$ for every $x\ne\rho_T$. More generally, the lower bounds hold for any assignment of costs under which a leaf $z$ that is not coupled is charged at least half the height difference to the first vertex above $z$ having a coupled vertex below or equal to it, because this is all that condition $(\star)$ uses.

\subsection{Dependence on the threshold and the non-strict rule}
\label{subsec:scope-threshold}

The removal rule uses a strict inequality, as in~\cite{pegoraro2025}. The next proposition shows that the outcome only depends on the position of the threshold with respect to the bar lengths, and that the non-strict rule is a pruning at a slightly larger threshold.

\begin{proposition}[Thresholds]
\label{prop:thresholds}
Let $(T,f)$ be a finite merge tree.
\begin{enumerate}
\item\label{thr:weights} Let $x_1,\dots,x_i$ be leaves of $T$ such that, with $T_0=T$ and $T_j=T_{j-1}\setminus x_j$, each $T_{j-1}$ has at least two leaves and $x_j$ is a minimal leaf of $T_{j-1}$. If $T_i$ has at least two leaves, its least terminal weight is the length of a bar of $\cB_0(T)$.
\item\label{thr:same} If $0<\eps_1<\eps_2$ and no bar of $\cB_0(T)$ has length in $[\eps_1,\eps_2)$, then the runs at thresholds $\eps_1$ and $\eps_2$ are the same. In particular, for $r_\eps(T)<\tau\le\eps$, the outcomes at thresholds $\tau$ and $\eps$ and their canonical couplings coincide.
\item\label{thr:nonstrict} Let $\eps>0$ and let $\eps^+>\eps$ be such that no bar of $\cB_0(T)$ has length in $(\eps,\eps^+)$. The procedure that removes a minimal leaf as long as its terminal weight is at most $\eps$ has the same runs as the pruning procedure at threshold $\eps^+$. Hence Theorem~\ref{thm:A} holds for it with $r$ the largest length, at most $\eps$, of a bar of $\cB_0(T)$, and with $\cB_0(P)=\{I\in\cB_0(T):\ell(I)>\eps\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{thr:weights} Let $x_{i+1}$ be a minimal leaf of $T_i$ and $p_j=\fa_{T_{j-1}}(x_j)$ for $j\le i+1$. The construction in the proof of Lemma~\ref{lem:adapted} uses only that each $x_j$ is a minimal leaf of $T_{j-1}$; applied to $x_1,\dots,x_{i+1}$ it gives an elder order for which $x_j$ is not the least leaf of $T_{j-1}$ below $p_j$, for every $j\le i+1$. The induction~\eqref{eq:induction} in the proof of Theorem~\ref{thm:truncation} uses only this property, and it gives $\mu(x_{i+1})=p_{i+1}$. Hence the least terminal weight of $T_i$, which is $w_{T_i}(x_{i+1})=f(p_{i+1})-f(x_{i+1})$, equals $\ell(x_{i+1})$, the length of the bar $I_{x_{i+1}}\in\cB_0(T)$.

\ref{thr:same} A sequence $x_1,\dots,x_N$ is a run at threshold $\eps$ if and only if each $x_j$ is a minimal leaf of $T_{j-1}$, the least terminal weight of $T_{j-1}$ is smaller than $\eps$ for $j\le N$, and $T_N$ has one leaf or its least terminal weight is at least $\eps$. By~\ref{thr:weights} all these weights are lengths of bars of $\cB_0(T)$, and a bar length is smaller than $\eps_1$ if and only if it is smaller than $\eps_2$. So the two thresholds have the same runs. If $r_\eps(T)<\tau\le\eps$, no bar has length in $[\tau,\eps)$, since the bar lengths smaller than $\eps$ are at most $r_\eps(T)$.

\ref{thr:nonstrict} The runs of the non-strict procedure are characterized as in~\ref{thr:same}, with ``at most $\eps$'' and ``larger than $\eps$'' in place of ``smaller than $\eps$'' and ``at least $\eps$''. A bar length is at most $\eps$ if and only if it is smaller than $\eps^+$. Finally $r_{\eps^+}(T)$ is the largest bar length smaller than $\eps^+$, that is, at most $\eps$, and the bars of length at least $\eps^+$ are those of length larger than $\eps$.
\end{proof}

\subsection{Relation with two results of the literature}
\label{subsec:scope-literature}

Two parts of the proof of Theorem~\ref{thm:A} can be replaced by known theorems, at the price of their hypotheses.

The first is the upper bound for the canonical coupling. By Proposition~\ref{prop:thresholds}\ref{thr:same}, $C_\tau=C_\eps$ for every $\tau$ with $r_\eps(T)<\tau\le\eps$; Lemma~3 of~\cite{pegoraro2025}, applied at each such threshold, gives $\norm{C_\eps}\le\tau/2$, and letting $\tau$ decrease to $r_\eps(T)$ gives $\norm{C_\eps}\le r_\eps(T)/2$. Thus the bound~\eqref{eq:intro-pegoraro-bound} already implies the upper bound of Theorem~\ref{thm:A} once pruning is known to be a truncation, for trees with injective heights. Proposition~\ref{prop:canonical} proves it directly and shows that it is an equality.

The second is the lower bound for the interleaving distance. The inequality $\dB\le\dI$ holds for all merge trees~\cite{morozov2013}; it also follows from the algebraic stability theorem for persistence modules, see Bauer and Lesnick~\cite{bauer-lesnick2015} and Lesnick~\cite{lesnick2015}, applied to the persistent homology of degree zero. Combined with Proposition~\ref{prop:capacity-barcodes} it gives $\dI(T,P_\eps(T))\ge r_\eps(T)/2$. Proposition~\ref{prop:capacity-interleavings} obtains the same bound from the order structure alone.

\section{Exact finite checks}
\label{sec:checks}

The results above are proved for all finite merge trees. The computations reported here were run as a safeguard against errors in the conventions, in particular in the transcription of the cost of a coupling; they are not part of the proofs. All of them use integer or rational arithmetic, fixed random seeds, and the published formulas for the costs. The programs, their recorded outputs and the instructions to run them are archived on Zenodo under the MIT license~\cite{code}.

\subsection{Pruning and the canonical coupling}
\label{subsec:checks-pruning}

The first program, \texttt{pruning\_verify.py}, generates $10\,000$ trees with injective integer heights, between $2$ and $64$ leaves, and internal vertices with two to five children. For each of them it computes the barcode by a recursion on the elder rule, the pruning by an independent implementation of the removal rule, and the cost of the canonical coupling from the ancestors of the retained vertices. Over $66\,578$ thresholds and $1\,092\,826$ removed bars it confirms that the removed bars are exactly those shorter than the threshold, with endpoints and multiplicities, that the essential bar is preserved, that the removal lengths are nondecreasing, and that twice the cost of the canonical coupling is the largest removed length.

The second program, \texttt{generalized\_checks.py}, covers trees with repeated heights and all tie-breaking choices. On $6\,000$ trees with at most $6$ leaves it enumerates all runs of the procedure at every relevant threshold, $55\,220$ runs in total, and for each run it checks the statements of Theorem~\ref{thm:truncation} for the adapted elder order of Lemma~\ref{lem:adapted}, the cost $r_\eps(T)/2$ and the constrained property of the canonical coupling (Proposition~\ref{prop:canonical}), the independence of the barcode from the elder order (Proposition~\ref{prop:rank}), and Proposition~\ref{prop:thresholds}\ref{thr:nonstrict}. It also evaluates Example~\ref{ex:unary}.

\subsection{All couplings of small trees}
\label{subsec:checks-couplings}

The program \texttt{pruning\_crosscheck.py} takes $120$ trees with at most $5$ leaves and their prunings, $417$ pairs in total, enumerates all couplings between the two trees of each pair, and computes four minima: over the couplings with a defined cost, over the constrained ones, and over the same two classes restricted to couplings whose minimal elements are leaves. The four minima are equal to $r_\eps(T)/2$ for every pair.

The program \texttt{generalized\_checks.py} repeats the enumeration on $2\,500$ pairs formed by a tree with at most $4$ leaves, with or without repeated heights, and one of its prunings. Among the $137\,412$ couplings of these pairs, the cost is undefined exactly for those described in Lemma~\ref{lem:admissible}; the minimum over the admissible couplings and the minimum over the constrained ones equal $r_\eps(T)/2$ for every pair; and inequality~\eqref{eq:capacity} holds for every admissible coupling $C$ and every bar length $\tau>2\norm{C}$. On $1\,200$ further pairs the minimum is recomputed with the subtree reading of Proposition~\ref{prop:weak-reading}, with the same value. Finally, on $6\,000$ pairs of unrelated trees with at most $4$ leaves, of which $4\,000$ have injective heights, the minimal cost of an admissible coupling is compared with the lower bounds of Theorem~\ref{thm:B} and, as a substitute for the interleaving distance, with the two inequalities of Theorem~\ref{thm:C} for independent thresholds; for injective heights the two quantities are equal by~\cite{pegoraro2025}. No check fails.

\subsection{Availability}
\label{subsec:checks-availability}

The deposit~\cite{code}, \doi{10.5281/zenodo.25037463}, contains the three programs, their outputs as recorded when the checks were first run, and a script \texttt{run\_all.py} that runs the three programs again and compares the counts and the hashes of the examined cases with the recorded outputs. A README file relates every check to the statement that it concerns. The programs need Python~3 and, for \texttt{pruning\_crosscheck.py} only, NumPy; the complete set of checks runs in about one minute on a laptop, and the option \texttt{-{}-quick} runs a reduced version in about twenty seconds.

\section{Concluding remarks}
\label{sec:conclusions}

Conjecture~2 of~\cite{pegoraro2025} is true, and more is true than was asked. The canonical coupling of a pruning is optimal among all couplings with a defined cost, with or without the constraint of~\cite{pegoraro2025}, and its cost is not merely bounded by half the threshold: it is half the largest bar that the pruning removes. The same number is the interleaving distance and the bottleneck distance between the tree and its pruning, so for these pairs the three ways of measuring the change, by matching vertices, by continuous maps and by matching bars, agree.

The proofs separate cleanly into a construction and an obstruction. The construction is the elder fold, which exists because a set of leaves defined by a persistence threshold always contains the elder leaf of every point it reaches. The obstruction is a count of leaves, and it is insensitive to the kind of comparison used: it applies to sets of pairs that satisfy only two of the four coupling axioms, to pairs of maps of which only one is order preserving, and to matchings of barcodes. This is why the optimality of pruning does not depend on the finer conventions in the definition of the cost, as Section~\ref{sec:scope} shows, and why it extends from prunings to arbitrary competitors with a bounded number of leaves in Theorem~\ref{thm:B}.

Two hypotheses of~\cite{pegoraro2025} turn out to play opposite roles. Injectivity of the heights is not needed: with repeated heights the outcome of pruning may depend on the choices made, but every outcome satisfies Theorem~\ref{thm:A}. The absence of one-child vertices, which is not stated in~\cite{pegoraro2025}, is indispensable, by Example~\ref{ex:unary}.

Several questions are left untouched. The equality $\dIc=\dI$ is proved only for a tree and its prunings and for the optimal approximations of Theorem~\ref{thm:B}; it gives no information on the triangle inequality for $\dIc$, which remains conjectural~\cite{pegoraro2025}. Theorem~\ref{thm:C} bounds $\dI(T,G)$ by a maximum, while the reverse comparison~\eqref{eq:thmC-two-sided} is additive; whether the sum can be improved there is not known to the author. Finally, the fold is defined for finite merge trees only, and its extension to merge trees with infinitely many leaves, where pruning is replaced by the erasure of short branches, is not addressed here.

\end{document}